\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,top=25mm,bottom=27mm,footskip=12mm]{geometry}
\usepackage{amsmath,amsthm}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb}
\usepackage{array,booktabs,microtype}
\usepackage[unicode,hidelinks,bookmarksnumbered=true]{hyperref}
\hypersetup{
  pdftitle={Reusable Private-Key and Public-Key Unclonable Encryption with Adaptive Decryption from Plain LWE},
  pdfauthor={Peiwei Wu, Qian Peng},
  pdfsubject={Standard-model private-key and public-key unclonable encryption with exact replay-excluding adaptive decryption under polynomial-modulus Plain LWE},
  pdflinkmargin=0.25pt
}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\title{Reusable Private-Key and Public-Key Unclonable Encryption\\with Adaptive Decryption from Plain LWE}
\author{Peiwei Wu, Qian Peng\thanks{Corresponding author. Email: \href{mailto:qianpeng@student.unimelb.edu.au}{\texttt{qianpeng@student.unimelb.edu.au}}}}
\date{2027-01-02; expanded 2027-01-03}

\begin{document}
\maketitle

\begin{abstract}
In reusable-key unclonable encryption, releasing the classical decryption key
lets separated recipients decrypt ordinary ciphertexts locally, yet an exact
pure-ciphertext replay oracle retains the challenger's preparation coins and
decrypts orthogonal payloads under that header. From polynomial-modulus
decisional Plain LWE, we build standard-model private-key and public-key schemes
meeting this guarantee without random oracles or indistinguishability
obfuscation. Part~I (released January~2, 2027) gives a private-key BB84 scheme
in the independent-challenge, adaptive-selection game: after adaptive coherent
decryption queries, the adversary selects a challenge and splits its state
between two noncommunicating recipients given all tested keys, all other
challenge bits and coins, and exact coherent decryption. Joint recovery has
probability at most $1/2+\operatorname{Adv}^{\mathrm{LWE}}_D+\nu$ with
advantage multiplier $K=1$ (at polynomial runtime and sample cost) against
single-secret LWE; the same bound holds for the parity of a nonempty subset
selected at the split, withholding the bit and coins of one member. Part~II
(added January~3, 2027) builds a public-key Clifford scheme with classical keys
for any polynomial message length: one public key serves polynomially many
ordinary encryptions, while on one protected challenge---under both
consumed-input channels and a coherent reversible XOR unitary, before and after
key release---two entangled recipients win jointly with probability at most
$1/2+\operatorname{negl}(n)$. Sharp unconditional capacity bounds explain why
independent receiver-opening simulations cover one challenge.
\end{abstract}

\section*{\pdfbookmark[0]{Unified results, scope, and security notions}{overview}Unified results, scope, and security notions}

Reusing a classical key across adaptive decryption queries creates two distinct
obstacles once that key is later released to two separated quantum recipients.
Before separation, decryption queries on arbitrary malformed headers must not
leak the hidden conjugate basis or bind the reduction to a single challenge;
after separation, even though ordinary decryption is locally computable, the
tested replay oracle still depends on the challenger's private preparation coins
on the challenge header. This paper resolves both obligations in the plain model
(without random oracles or indistinguishability obfuscation) from
polynomial-modulus decisional learning with errors (Plain LWE), unifying two
constructions with classical keys and quantum ciphertexts:

\begin{itemize}
\item \textbf{Part~I (Sections~\ref{sec:experiment}--\ref{sec:batch}): Reusable
private-key unclonable encryption with exact quantum CCA2 queries.} Each user
holds a fixed reusable classical secret key and encrypts messages of unbounded
polynomial length using BB84 bodies. In the independent-challenge,
adaptive-selection game, after adaptive coherent decryption queries, the pirate
selects a challenge index $J$ and splits its state between two noncommunicating
recipients, who receive all tested keys, every other challenge bit and
preparation coin, and continued access to the exact decryption unitary rejecting
the span of recorded pure bodies. Theorem~\ref{thm:selection} bounds their joint
win probability by $\tfrac12+\operatorname{Adv}^{\mathrm{LWE}}_D+\nu$ with
advantage multiplier $K=1$ (at substantial polynomial runtime and sample cost).

\item \textbf{Part~II (Sections~\ref{sec:pk-statement}--\ref{sec:pk-obstruction}):
Reusable public-key unclonable encryption with adaptive decryption and exact
pure-ciphertext replay exclusion.} A single classical key pair $(pk,sk)$ supports
any polynomial number of ordinary public encryptions of any fixed polynomial
message length $\ell(n)$, without fixing a query bound at setup. For one
protected challenge, the adversary may query an adaptive decryption oracle before
the challenge, between the challenge and separation, and---after both separated
recipients receive the actual classical secret key $sk$---through separate
stateless copies of the tested decryption service. Theorem~\ref{thm:pk-main}
bounds joint prediction by $\tfrac12+\operatorname{negl}(n)$ for both a
consumed-input decryption channel and a coherent, ciphertext-register-preserving
XOR unitary (Section~\ref{sec:pk-coherent}). Section~\ref{sec:pk-obstruction}
gives sharp unconditional receiver-opening capacity bounds separating this
single-challenge proof method from multi-challenge extensions.
\end{itemize}

\begin{center}
\small
\renewcommand{\arraystretch}{1.28}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.24\linewidth}@{\hspace{.03\linewidth}}>{\raggedright\arraybackslash}p{.34\linewidth}@{\hspace{.03\linewidth}}>{\raggedright\arraybackslash}p{.35\linewidth}@{}}
\toprule
Feature & Part~I (Private-key) & Part~II (Public-key) \\
\midrule
Keys & Classical, reusable per user & Classical $(pk,sk)$, reusable $pk$ \\
Quantum payload & BB84 states & Random Clifford basis states \\
Ordinary encryptions & Any polynomial number & Any polynomial number (public) \\
Protected challenges & Many independent bits; adaptive selection at split & One protected challenge \\
Adaptive decryption & Exact coherent XOR unitary~\eqref{eq:decryption} (pre- and post-split) & Consumed channel (Sec.~\ref{sec:pk-statement}--\ref{sec:pk-composition}) and coherent XOR unitary~\eqref{eq:pk-unitary} (Sec.~\ref{sec:pk-coherent}) \\
Joint win bound & $\tfrac12+\operatorname{Adv}^{\mathrm{LWE}}_D+\nu$ ($K=1$) & $\tfrac12+\operatorname{negl}(n)$ \\
Post-split replay analysis & Query-sensitive simultaneous Goldreich--Levin (Sec.~\ref{sec:parity}) & Clifford mixed-product and resolvent bound (Sec.~\ref{sec:pk-two-player}, \ref{sec:pk-coherent}) \\
\midrule
Plain decision-LWE & $q=2^{8\lceil\log_2(n+1)\rceil}$; error mass proportional to $e^{-j^2/n^2}$ & $q=P^{128}$; error mass proportional to $e^{-\pi j^2/n^2}$ \\
Local notation & $K$: advantage coefficient; $L$: qubits; $m$: total input rows & $K$: denominator bound; $L$: hash input bits; $m$: branch width \\
\bottomrule
\end{tabular}
\end{center}
In Part~I ordinals start at one. In Part~II $[D]=\{0,\ldots,D-1\}$;
``first'' and ``last'' refer to positions in the displayed order. In the Pauli
phase $i^{a\cdot b}$ the exponent counts joint ones over the integers.

\subsection*{Relation to standard quantum CCA2 notions}

Neither Part~I nor Part~II claims logical equivalence to every existing quantum
chosen-ciphertext notion in the literature. Three standard frameworks differ in
model and target functionality:
\begin{enumerate}
\item \emph{Boneh--Zhandry}~\cite{bz13} allow superposition decryption queries
to classical encryption schemes. Their qCCA game does not ask two recipients
to win after key disclosure.
\item \emph{Alagic--Gagliardoni--Majenz}~\cite{agm18} define symmetric-key
QIND-CCA2 for quantum messages by bounding the win probability in QCCA2-Test
minus the cheating probability in QCCA2-Fake. The latter uses an entangled
plaintext-reference pair, not a recorded pure challenge prepared from coins.
\item \emph{Barooti et al.}~\cite{bghmsvw23} use quantum public keys and
classical decryption keys. Section~3.1 defines IND-CCA2-EO for classical
ciphertexts; Section~3.2 treats CPA and CCA1 for quantum ciphertexts and
leaves the adaptive extension open in that framework.
\end{enumerate}
Accordingly, both parts of this paper work with an explicit \emph{classical-message,
exact pure-ciphertext replay-exclusion} experiment: on any query whose classical
header matches a challenge header, the tested oracle rejects precisely the
recorded pure challenge state(s) prepared by the challenger's coins and applies
ordinary decryption to the orthogonal complement, while acting as ordinary
decryption on all other headers. In particular, the experiment does \emph{not}
prohibit queries carrying the challenge header with an orthogonal valid payload;
blocking all challenge-header queries occurs only inside proof hybrids and is
justified via quantum ciphertext integrity before separation.

Once $sk$ is disclosed to Bob and Charlie after separation, ordinary
decryption becomes locally computable and the one-time encryption key or Clifford
table carried by the header is deliberately recoverable by both receivers. What
remains protected is their \emph{simultaneous recovery of the challenge bit}, even
with continued access to the tested replay oracle whose exclusion condition
retains information about the challenger's private preparation coins.

\subsection*{Summary of Part~I guarantees and limitations}

In Part~I the pirate splits ciphertexts, not decryption keys. It may ask
polynomially many adaptive left/right questions across users, select a question
after seeing the entire batch, and base that choice on quantum decryption calls.
Write $B=\tfrac12+\operatorname{Adv}^{\mathrm{LWE}}_D+\nu$, with $D$ as in
Theorem~\ref{thm:selection} and $\nu$ as in~\eqref{eq:combined}.
\begin{center}
\small
\renewcommand{\arraystretch}{1.28}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.58\linewidth}@{\hspace{.04\linewidth}}>{\raggedright\arraybackslash}p{.38\linewidth}@{}}
\toprule
Part~I joint task & Guarantee \\
\midrule
Answer the selected bit, given the remaining bits and their preparation coins.
  & Success probability at most $B$. \\
Answer the XOR on any selected nonempty subset, including the entire batch. Disclose all bits and coins except those of one member.
  & Success probability at most $B$. \\
Output vectors without bit or coin disclosure; score the weight jointly correct, with weights fixed at the split.
  & Expected score at most $B$. \\
Duplicate the full independent vector exactly without bit or coin disclosure.
  & For two challenges, $B$ is sharp up to security terms. See Section~\ref{sec:batch} for the general bound. \\
\bottomrule
\end{tabular}
\end{center}

The mean score and exact duplication measure different outcomes. We do not claim
the blind-guess benchmark $2^{-t}$ for duplicating a vector of $t$ independent
bits, or an optimal general full-vector bound. A repeated common bit after key
release is outside Theorem~\ref{thm:selection}. The all-left versus all-right
corollary in Section~\ref{sec:batch} ends \emph{before} key release and does not
give two-recipient security. Neither part claims single-decryptor encryption
(SDE), unrestricted multi-challenge public-key security, or impossibility results
for those primitives.

\bigskip
\part*{Part I: Reusable Private-Key Unclonable Encryption with Exact Quantum CCA2 Queries}
\addcontentsline{toc}{part}{Part I: Reusable Private-Key Unclonable Encryption with Exact Quantum CCA2 Queries}

\section{Private-key experiment}\label{sec:experiment}

All algorithms use finite quantum circuits. Creation, corruption, encryption and
challenge requests are classical. The adaptive chosen-ciphertext (CCA2) interface
allows fully coherent decryption as defined below.
Public parameters are determined by $n\ge 2$. Classical requests and responses use
canonical bit strings. The symbol $\bot$ is distinct from all bit strings. A quantum
polynomial-time (QPT) strategy
can keep private quantum registers, adaptively measure, and use entanglement. Its running
time is polynomial, without a universal exponent fixed by the scheme.
In both parts, uniform QPT reductions use efficiently available polynomial
bounds and efficiently prepared initial states, including prior entanglement.
In the nonuniform variant we allow the same setup-independent advice model
for strategies and LWE distinguishers. The terminal information-theoretic
arguments impose no such efficiency restrictions.

\begin{enumerate}
\item The pirate creates users, obtains fresh encryptions of chosen bit strings, corrupts users
for their entire keys, and makes decryption calls. It can interleave these with challenge
requests $(u,m_0,m_1)$, where the user is uncorrupted and the two strings have the same
length. Request $j$ draws its \emph{own} independent fair $b_j$ and delivers one
encryption of $m_{b_j}$. It immediately records the exact issued ciphertext under that
user. There is no restriction on earlier decryption calls. Tested users cannot be
corrupted before the split. A user corrupted earlier cannot be tested. These are the only
restrictions on adaptive key disclosure.
\item After at least one challenge the pirate designates any issued index $J$ and distributes
an arbitrary bipartite state to Bob and Charlie. They receive the classical challenge
requests and headers, $J$, the full keys of \emph{all} tested users, and
$(b_i)_{i\ne J}$. They also receive the preparation coins of the other challenges. No
preparation coins of challenge $J$ are supplied.
\item Bob and Charlie have separate copies of the services from the common split history, with
the same frozen challenge exclusions. They retain encryption, decryption, and access to
unrelated users including adaptive corruption. New ordinary encryptions are unrestricted.
Local use of released keys is unrestricted as well. There is no communication, shared
mutable memory, or feedback between the copies. They win if both output $b_J$.
Let $p_{\mathrm{win}}$ denote their joint win probability. We require valid
selections. Only an invalid common pre-split schedule or a common stop through
the split receives an independent fair score. Thereafter each service rejects
invalid requests locally, and a missing or invalid guess defaults locally to
$0$; neither party can trigger a joint fair reset.
\end{enumerate}

The challenger may test \emph{any} bit $b_J\oplus f$ where $f$ is efficiently computed
from the remaining bits and common data available to the recipients. They can XOR off
$f$. In particular the pirate may select any nonempty set of indices and use the XOR of
those bits, taking any one member for $J$. There is no requirement that the selected
users or indices be fixed in advance.

In the simultaneous version the pirate assigns a distribution on indices at the split,
and both recipients output complete vectors. Here they get the keys and the exact
services, with no disclosure of the hidden bits or challenge coins. Score the total
weight of indices where both are correct. This includes the fraction of the whole batch
both recover. For an efficiently sampled distribution, sample $J$ at the split and have
the recipients ignore the extra information and return just component $J$. Expected
scores agree exactly. The same argument applies to a weighted family of nonempty parity
tests. The bound applies directly to doing better than half in expectation. Requiring two
exact copies of a whole vector with a $2^{-t}$ benchmark is a different game.
Section~\ref{sec:batch} gives the corresponding full-vector bound.

\subsection{Exact decryption interface}

A ciphertext has a classical header $H$ and an $L$-qubit register. The key and the nonce
in $H$ determine an orthonormal basis $|y^\theta\rangle$ indexed by $y\in\{0,1\}^L$. An
honest body is a single such vector. Let $\mathcal L$ contain all recorded triples
$(u,H,x)$, with $x$ the label of the issued body. Define $d_{\mathcal L}(u,H,y)$ to be
$\bot$ on a listed triple and the \emph{ordinary} decoding function otherwise. Invalid
encodings and unknown users reject. For an appropriate fixed output encoding at each
query width, the qCCA2 service is the linear extension of
\begin{equation}\label{eq:decryption}
|u,H\rangle|y^\theta\rangle|v\rangle\ \longmapsto\
|u,H\rangle|y^\theta\rangle
|v\oplus \operatorname{code}(d_{\mathcal L}(u,H,y))\rangle .
\end{equation}
We encode variable-width classical fields with a length prefix, a validity flag,
and zero padding so that each value has a unique valid representation. The definition permits coherent superpositions
of users, lengths and headers, and entanglement with all caller registers. It is a
permutation in a complete orthonormal basis. It can be run by a controlled basis change,
a reversible classical computation with a lookup through the actual list, and the inverse
basis change. Each deterministic finite classical computation here can be made reversible
by writing each gate output in a fresh bit, copying the final value by XOR and reversing
the gates.

In a fixed user and header block this is precisely rejection on the span of the recorded
pure bodies, followed by ordinary decryption on the orthogonal complement. Multiple
records in the same block are in the same basis, even on nonce collisions. No unlisted
basis vector is excluded. A superposition is handled by linearity. A discontinuous test
for equality of an arbitrary unknown ray is unnecessary. The classical-response version
submits classical labels and a body, measures the answer and discards the query. It is
simulated by~\eqref{eq:decryption}, as are restrictions to classical query descriptions.

\section{Parameters and private-key theorem}\label{sec:parameters}

Throughout Part~I we work over $\mathbb F_2$ unless a different ring is displayed,
write $+$ for XOR on bit strings, and take all bit-length logarithms in base two.
The construction uses the integer parameters below.

\begin{center}
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}lll@{}}
\toprule
Symbol & Value & Role \\
\midrule
$k,q,\mu$ & $\lceil\log_2(n+1)\rceil,\ 2^{8k},\ 4n$ & modulus and rows per block \\
$b_e$ & $(2k+1)\mu+2n$ & joint error sampler bits \\
$d$ & $8k(\mu n+n)+b_e$ & generator seed length \\
$a$ & least power of two $\ge n$ & tag length \\
$z$ & $d+1$ & protected word length \\
$L$ & $6(a+d+8n)$ & number of BB84 qubits \\
$f$ & $L+zL+aL+z+2a$ & bits derived at a nonce \\
\bottomrule
\end{tabular}
\end{center}

The only assumption is decisional learning with errors (Plain LWE).
With a single uniform $s\in\mathbb Z_q^n$, a
uniform $m\times n$ matrix $A$ and independent errors of mass proportional to
$\exp(-j^2/n^2)$ on $j\in\mathbb Z$, compare $(A,As+e\bmod q)$ with $(A,u)$ for
independent uniform $u\in\mathbb Z_q^m$. Write $\operatorname{Adv}^{\mathrm{LWE}}_D$ for the
absolute gap of the acceptance probabilities. The Gaussian parameter in the
$\exp(-\pi j^2/r^2)$ convention is $r=\sqrt\pi n$. We assume negligible advantage at
polynomial row counts. The modulus satisfies $q<(2(n+1))^8$. No hardness conclusion about
these parameters is needed or inferred.

Let powers of two $N,T$ bound the numbers of users and challenges, and let integers
$E,Q,M\ge1$ bound total pre-split issuances, decryption calls in each of the three
stages separately, and the largest message or queried payload-component length. These are
analysis bounds from a given circuit family. They impose no restrictions on the
construction. Define
\begin{equation}\label{eq:parameters}
\begin{aligned}
 R_0&=NT,\qquad H_0=2^{\lceil\log_2(f\,n(d+2)+M)\rceil},\qquad W=R_0H_0,\\
 m&=4096 W^2\mu,\qquad h_0=16(n^2+1),\\
 \epsilon_g&=\mu\big(e^{-n^2}+(2n^2+1)2^{-2h_0}\big)+2^{-2n},\\
 \epsilon_{\mathrm{pre}}&=2Q\,2^{-n/2}+E2^{-n}
                      +2Q\sqrt{(2M+z)2^{-a}},\\
 \epsilon_{\mathrm{bit}}&=\tfrac14\,2^{-n}
       +\tfrac14(1+8Q)^2(2^{-3n}+2^{-2n-1}).
\end{aligned}
\end{equation}
\begin{theorem}[Private-key adaptive selection]\label{thm:selection}
For every such QPT strategy there is a QPT distinguisher $D$ on the above $m$ rows such
that
\begin{equation}\label{eq:theorem}
p_{\mathrm{win}}-\tfrac12
\ \le\ \operatorname{Adv}^{\mathrm{LWE}}_D
       +R_0(\epsilon_{\mathrm{pre}}+\epsilon_{\mathrm{bit}})+W\epsilon_g .
\end{equation}
\end{theorem}

The scheme has perfect correctness, a fixed reusable key per user, unbounded
polynomial message length, no setup string, and no limit fixed at setup on
users, ciphertexts, challenges, or queries. All users use independent keys.
The advantage multiplier in~\eqref{eq:theorem} is exactly $K = 1$ against one
ordinary classical single-secret decisional LWE input with polynomially many
rows; the reduction uses polynomially many independent executions of the
adversary, so neither running time nor sample count has constant overhead.
All additive terms are explicit statistical bounds. A polynomial times $2^{-n/2}$ is
negligible since its logarithm is $O(\log n)-n/2$. The other decay rates
in~\eqref{eq:parameters} are at least as fast up to polynomial factors. There is no
computational term inside a root. The reduction uses fresh invocations of the given
circuits, with fresh randomness at each invocation. In a nonuniform circuit model with
advice, polynomially many independent copies of the original setup-independent advice
suffice. No cloning of an unknown input register is used.

\subsection*{Proof outline}

\textbf{Unknown basis under adaptive use.} For one guessed user and challenge, pairs of
key descriptions agree at every other nonce. Before the split a private binary syndrome
and a polynomial hash bound the weight on which the exact service differs from temporary
rejection at this nonce. This comparison includes a changed classical payload, a changed
tag, and a different body under an unchanged header. The key comparisons use a single
retained key for the whole execution, including its disclosure.

\textbf{Exact rejection after release.} For fixed classical header and user, honest
bodies belong to the same orthonormal basis. The real oracle rejects the span of the
recorded vectors and acts ordinarily on the complement. Both recipients keep that
service. Once the basis is known the remaining challenge-dependent check is an equality
query on one hidden string. The proof bounds the two local search procedures together
with their equality queries, then derives their joint prediction bound. No assertion that
a holder of the intact body rarely hits the excluded state is needed.

\section{A bit generator and its use in expansions}\label{sec:generator}

To ensure that simulating discrete Gaussian errors introduces no hidden
randomness assumption, we specify the finite-precision sampler explicitly. From
a uniform $d$-bit seed, the generator reads a uniform $\mu\times n$ matrix and a
uniform secret in $\mathbb Z_q^n$, leaving $b_e$ bits for the error sampler below.

We first truncate each error to $[-n^2,n^2]$. Its omitted mass is at most
$2e^{-n^2}\sum_{j\ge1}e^{-2j}<e^{-n^2}$ by comparing to the weight at zero. At
$t=j^2/n^2\in[0,n^2]$ use the rational weight $\sum_{i=0}^{h_0-1}(-t)^i/i!$. The Taylor
remainder is at most $t^{h_0}/h_0!$ since the absolute derivatives on this interval are
at most one. Integrating $\ln x$ from $1$ to $h_0$ bounds $\ln(h_0!)$ from below by
$h_0\ln h_0-h_0+1$. Hence the weight error is at most $(e/16)^{h_0}<2^{-2h_0}$. The
weights are positive since $e^{-n^2}>2^{-2h_0}$. Normalizing changes total variation by
at most the sum of the absolute weight errors. Indeed, in the half-$\ell_1$ difference
first divide both families by the true total, at least one, and then correct the
approximate total. Its discrepancy is at most the same sum.

Ordering the product of these normalized rational laws lexicographically, we
invert its cumulative intervals on a single uniform grid of mesh $2^{-b_e}$ with
left endpoints included. A single interval has probability error at most one mesh. There are at most
$(2n^2+1)^\mu\le 2^{(2k+1)\mu}$ intervals. To implement inversion, subdivide the current
interval according to the next coordinate, take the child containing the grid point and
repeat. Each stage needs only $2n^2+1$ rational weights, and the product denominators
have polynomial bit length. The per-coordinate variation bounds add by telescoping the
product distributions. The whole sampler therefore has variation at most $\epsilon_g$.

Let $G_1$ return the first $d+1$ bits of the fixed-width encoding of $(A,As+e\bmod q)$ so
generated. The available length minus $d$ is $(16k-6)n\ge1$. Substituting the same prefix
of a true LWE block costs at most $\epsilon_g$ in any event probability, including an
event measured by a quantum circuit. This follows by averaging its conditional
probabilities in $[0,1]$. The uniform block gives exact uniform bits.

We parse $G_1$ into a new $d$-bit seed and one output bit, iterating for $\ell$
steps to produce $\operatorname{Stream}_\ell$ of $\ell$ emitted bits. For $G$, we
iterate $d+2$ steps and include the last seed, giving $2d+2$ bits. Replacing
steps from the first onward by independent uniform outputs leaves the input to
the next step uniform and independent of the emitted prefix. If the
\emph{initial seed is hidden and used only in the expansion}, the transition at
a designated step can insert a challenge block without knowing that step's input
seed: the simulator generates the independent prefix, substitutes the supplied
$d+1$ bits, and finishes the remaining steps honestly. This proves the full
hybrid statement for both expansions, including their lengths. We invoke this
fact only where the hidden-seed condition is proved.

\section{\texorpdfstring{T\kern.06em wo}{Two} keys agreeing everywhere except one nonce}\label{sec:keys}

We give the point-function construction explicitly. It uses one correction word per depth
as in two-party distributed point functions. No random function oracle is used.

A one-bit key consists of a $d$-bit root seed, a control bit, $n$ triples
$(C_i,D_{i,0},D_{i,1})$ of lengths $d,1,1$, and a final bit $c$. \emph{Real key
generation chooses every bit independently and uniformly.} For input $h\in\{0,1\}^n$,
start at the root $(s,t)$. At depth $i$, parse $G(s)$ as two pairs $(s_j,v_j)$ of lengths
$d,1$, $j=0,1$. For $j=h_i$ continue with
\[
(s_j+t C_i,\ v_j+tD_{i,j}).
\]
At the end output $s[1]+tc$ where $s[1]$ is the first seed bit. Concatenate $f$
independent such functions to obtain $F_K(h)$. The reusable private key has $f(d+2)(n+1)$
bits.

For the proof, given $h_*$, sample \emph{two} roots with independent seeds and
complementary control bits in random order. Along $h_*$ expand both current seeds with
$G$, writing superscripts $0,1$ for the two roots. At depth $i$ put $b=(h_*)_i$ and
choose common corrections
\[
C_i=s^0_{1-b}+s^1_{1-b},\qquad
D_{i,j}=v^0_j+v^1_j+[j=b].
\]
Update both states on the path using the evaluation rule. The controls stay complementary
on the path. At the first departure from the path both the seeds and controls coincide,
so they coincide forever. Setting the common last bit to $c=1+s^0[1]+s^1[1]$ from the two
final path seeds ensures that the two keys agree at every $h\ne h_*$ and take opposite values at
$h_*$.

\textbf{Marginal of a single key.} Holding fixed which root is kept, we replace the other
root's expansion on the path by fresh uniform bits at successive depths starting at the
top. At the next depth its current seed is independent uniform conditional on the
retained root and all corrections so far. This holds initially. In a replaced expansion
the two fresh child controls and the off-path seed supply independent uniform masks for
the new corrections. The fresh path seed is unused in those corrections, and adding a
determined correction preserves uniformity. The other current control is determined by
complementarity. These facts prove the induction, and at the last depth the hidden final
seed makes $c$ fresh uniform. The fully replaced marginal is exactly real key generation.
Each replacement uses the expansion proof of Section~\ref{sec:generator}, since only the
hidden expansion output is needed. One may generate the visible prefix and forget the
hidden path seed before inserting that output. The earlier joint root pair need never be
handed to a computational distinguisher.

For $f$ output bits we use independent pairs, drawing an independent uniform target value
$Y\in\{0,1\}^f$ and retaining, for each bit, the root yielding the prescribed bit of $Y$ at
$h_*$. Given all pairs, these choices are independent fair choices, since each pair has
opposite outputs there. Consequently the distribution of the \emph{retained key alone},
even with $h_*$ specified, is obtained from the real key by reversing at most $f\,n(d+2)$
bit-generator replacements. At that endpoint the pairs may be restored as latent
variables. Conditional on them $Y$ is still uniform, and the exact same evaluation at
every other nonce works for every choice of $Y$. This last assertion is pointwise and
therefore holds for coherent evaluation. Computing a retained key from the pairs and $Y$
is efficient.

The distinction between the two uses of this construction is important. All computational
comparisons run the entire experiment, including release, with a single retained key.
Only after those comparisons do we use the two-key representation for an
information-theoretic argument.

\section{Private-key encryption and decryption}\label{sec:encryption}

\subsection{A hash for variable-length headers}

We construct a binary field of dimension $a$ by repeated doubling starting from
$\mathbb F_2$. In a current field $K'$ the binary-linear map $v\mapsto v^2+v$ has kernel
$\{0,1\}$ because $v(v+1)=0$. Its image has half the field's size, so a basis vector $c'$
outside the image can be found by binary elimination. Adjoin a root of $X^2+X+c'$. This
polynomial has no root and a factorization of a quadratic would give one. Modulo this
polynomial each nonzero linear or constant representative has an inverse by polynomial
division and back substitution in the Euclidean algorithm, since the greatest common
divisor is one. Thus the extension is a field, with twice the binary dimension. Fix the
first usable basis vector at every step. Operations are polynomial time by reduction of
products in these binary bases. Identify its elements with $a$ bits.

For $P=p_1\cdots p_j$ of length $j=z+2\ell$, $\ell\ge0$, set
\begin{equation}\label{eq:hash}
h_\alpha(P)=\sum_{i=1}^{j}p_i\alpha^i+\omega\alpha^j,
\end{equation}
where $\omega$ is a fixed basis element outside $\{0,1\}$, available since $a\ge2$. Its
top coefficient $\omega+p_j$ is nonzero, different lengths have different degrees, and
every data bit occupies a positive degree. For $P'\ne P$ and any constant $v$, the
polynomial $h_X(P')+h_X(P)+v$ is nonzero and has degree at most the larger length. Because each root divides out a linear
factor, any nonzero polynomial of degree $d'$ vanishes at most $d'$ times. At a uniform $\alpha$ the probability of a
prescribed difference is therefore at most $(2M+z)2^{-a}$.

\subsection{Algorithms}

Let $\mathcal H=2^{-1/2}\left(\begin{smallmatrix}1&1\\1&-1\end{smallmatrix}\right)$, and
write $|x^\theta\rangle=\bigotimes_i\mathcal H^{\theta_i}|x_i\rangle$. This is a real
orthonormal basis for each $\theta$.

\textbf{Key generation} samples $K$ as in Section~\ref{sec:keys}. There is no changing
state.

\textbf{Encryption} of $m\in\{0,1\}^\ell$ chooses a fresh uniform $n$-bit $h$ and parses
\[
F_K(h)=(\theta,R,S,\kappa,\alpha,\tau)
\]
with $\theta\in\{0,1\}^L$, $R$ a $z\times L$ binary matrix, $S$ an $a\times L$ binary
matrix, $\kappa$ a $z$-bit pad, and $\alpha,\tau$ field elements. It then samples $x\in\{0,1\}^L$,
$s\in\{0,1\}$ and $k_s\in\{0,1\}^d$ independently uniformly, sets
\begin{equation}\label{eq:encrypt}
\begin{aligned}
 c_s&=m+\operatorname{Stream}_\ell(k_s),&
 c_{1-s}&\leftarrow\{0,1\}^{\ell}\ \text{uniformly},\\
 Z&=s\|k_s,& w&=Z+Rx+\kappa,\\
 P&=c_0\|c_1\|w,& v&=\tau+Sx+h_\alpha(P).
\end{aligned}
\end{equation}
and outputs $H=(h,P,v)$ together with $|x^\theta\rangle$. The lengths of $h,v,w$ are fixed and the two
payload components have equal length. The complete classical length is $n+2\ell+z+a$.

\textbf{Decryption} parses canonically or rejects. Given the measurement outcome $y$ in
basis $\theta$, reject unless
\[
v=\tau+Sy+h_\alpha(P).
\]
Read $s'\|k'=w+Ry+\kappa$ and output $c_{s'}+\operatorname{Stream}_\ell(k')$. Ordinary
decryption measures the answer. For~\eqref{eq:decryption} use this computation coherently
on basis labels with the stated list check. For an honest ciphertext $y=x$ with
certainty, the check is exact, the protected word equals $Z$, and the stream cancels.
Thus correctness is perfect even if honest nonces collide. This proof also gives a clean
coherent implementation of the ordinary decoder.

\section{Comparisons through the split}\label{sec:comparisons}

A useful elementary comparison is the following. Suppose two oracle unitaries agree off a
subspace with projector $\Pi$. On a unit vector $\phi$ the difference has norm at most
$2\|\Pi\phi\|$. For a sequence of calls, telescope the final state by using a reference
prefix and the other suffix, padding unused calls by identities. The final vector
difference is at most the sum of these costs on the reference query states. Adaptive
measurements and randomness may be retained in orthogonal records controlling the
remaining operations, which preserves their output probabilities. For two final unit
vectors $\xi,\eta$ the difference on any event is at most $\|\xi-\eta\|$. Indeed the
difference of their pure density matrices has trace zero and rank at most two. Squaring
and taking the trace gives $2(1-|\langle\xi,\eta\rangle|^2)$, so its positive eigenvalue
is at most $\|\xi-\eta\|$. An event effect is between zero and the identity, giving the
bound. Averaging over classical randomness uses $(\mathbb E\sqrt w)^2\le\mathbb Ew$ by
nonnegative variance. The comparison thus concerns the final joint event even if the
entire key is disclosed later.

\subsection{Centering the adaptive choice}\label{sub:centering}

To center the pirate's adaptive choice without conditioning on it, we select a
creation ordinal $i\in[N]$ and a challenge ordinal $j\in[T]$ independently
uniformly. The test returns the joint win bit if $J=j$ and challenge $j$ belongs
to user $i$. Otherwise it returns an independent fair bit. For every real
transcript just one pair counts, hence its acceptance is
\begin{equation}\label{eq:centered}
p_0=\tfrac12+(p_{\mathrm{win}}-\tfrac12)/R_0.
\end{equation}
The experiment halts with a fair bit whenever it becomes impossible for this
pair to count. In particular a pre-split corruption of $i$ gives a fair stop, as
does choosing another user at $j$. This procedure does not predict or condition
on the eventual choice. The pirate sees no guesses. We pre-sample $h_*$
independently for the nonce of challenge $j$ in advance and reserve it there.

Before request $j$, we alter the decryption service so that it rejects the block
$(i,h_*)$ on all headers and bodies. In the original prefix, before that request,
$h_*$ is independent of every query. Averaged squared mass on this block is at
most $2^{-n}$ even with user superpositions. The comparison costs at most
$2Q2^{-n/2}$. We then stop fairly if any \emph{other} pre-split issuance for $i$
draws $h_*$. Even in the changed game every such draw is fresh after its request,
so this costs at most $E2^{-n}$. These changes are confined to proof experiments.

\subsection{\texorpdfstring{T\kern.06em wo}{Two} computational changes}\label{sub:changes}

First replace user $i$'s key by the retained-key distribution of Section~\ref{sec:keys}
at $h_*$. This costs at most $f\,n(d+2)$ generator transitions. In all transitions the
simulator has the entire retained key, and simulates the actual oracle, record keeping,
post-split access and release. This holds even for queries before the adaptive choice of
$i$ as a tested user. Uncreated users can have keys sampled in advance.

Next, only in challenge $j$, replace $c_{1-s}$ by
\[
m_{1-b}+\operatorname{Stream}_\ell(k_{1-s}),
\qquad b=b_j,
\]
where $k_{1-s}$ is a fresh independent seed. The seed of the previously unused component
is used nowhere else. The record for rejection needs only $(i,H,x)$, and if this index is
not selected the test stops fairly without releasing that seed. Even ordinary decryption
of a modified body reads its seed from the protected word, with no access to encryption
coins. Thus the simulator needs only a stream, and can truncate a previously prepared
length-$M$ stream to the adaptive length. This takes at most $M$ generator transitions.

Write $p_1,p_2$ for the test probabilities immediately before and after these two changes
taken together. In the direction from $p_1$ to $p_2$ the transitions insert genuine
expansions in place of uniform ones. Reversing the replacements in Section~\ref{sec:keys}
starts with the last hidden level and moves up, so at every insertion the earlier hidden
levels are still uniform. Within an expansion insert the final generator step first and
work backwards. For different one-bit keys work one key at a time.

We define a distinguisher $D_0$ on a $\mu$-row block that selects one of the
$H_0$ positions uniformly (padding unused positions with a fair output), inserts
the input prefix from Section~\ref{sec:generator} at that position in one
simulation, and returns the \emph{complement} of the test. The two input laws correspond to the two adjacent experiments, up to the sampling
error. Its signed gap $\delta=\Pr[D_0(\mathrm{LWE})=1]-\Pr[D_0(\mathrm{uniform})=1]$ satisfies
\begin{equation}\label{eq:changes}
p_1-p_2\le H_0(\delta+\epsilon_g).
\end{equation}
The sign follows from complementing the later test on LWE and the earlier test on
uniform. Summing adjacent differences telescopes. There is one approximate Gaussian
substitution in a particular run. There is no need to estimate signs of individual gaps.
No idealized distribution from the following information-theoretic analysis has to be
recognized computationally.

\subsection{Authenticated body at the challenge nonce}\label{sub:authentication}

In the preceding experiment, we switch user $i$ to the latent-pair
representation of Section~\ref{sec:keys}. At the target nonce the six fields of
$F_K(h_*)$ are independent uniform conditional on all pairs. Every other nonce
is independent of the retained choices given the pairs, pointwise. No call
before $j$ or unrelated issuance reveals the choices, due to the two changes in
Section~\ref{sub:centering}. The pair representation is used only for user $i$.

We next extend the temporary rejection of the block $(i,h_*)$ from the issuance
of $j$ until the split, taking this extended-rejection experiment as the
reference. Conditional on reaching
the request, we may sample $w,v$ independently uniformly and solve~\eqref{eq:encrypt} for
$\kappa,\tau$. This is an invertible translation of independent uniform pads. In this
reference prefix, even conditional on $x,\theta$, the other challenge coins, $P,v$, and
all pairs, the matrix $S$ and the field element $\alpha$ remain independent uniform. The
claim includes all later adaptive pre-split operations. Every operation outside the block
uses keys independent of those two fields, and inside it the reference answers are fixed.
No record containing the secret pads is visible.

In the basis of~\eqref{eq:decryption} a disagreement requires an allowed ordinary
decryption at this nonce on $(P',v',y)$, hence
\begin{equation}\label{eq:collision}
v'+v=S(y+x)+h_\alpha(P')+h_\alpha(P).
\end{equation}
If $y\ne x$, each independent row of $S$ has fair inner product with $y+x$, since
flipping a coordinate with nonzero coefficient pairs the two outcomes. The probability is
$2^{-a}$. If $y=x$ and $P'\ne P$,~\eqref{eq:hash} bounds it by $(2M+z)2^{-a}$. If $y=x$
and $P'=P$, equality requires $v'=v$, which is precisely the excluded record.

For a coherent query, condition on $\theta$ to fix the orthonormal coordinates. The
squared norm on the disagreement space is the sum of the squared coordinate norms on the
disagreeing labels, including arbitrary remaining workspace. Each label's expected
indicator is bounded as above independently of those coordinate norms. The expected total
is at most $(2M+z)2^{-a}$, with no factor counting possible labels. The joint event
comparison therefore costs at most $2Q\sqrt{(2M+z)2^{-a}}$. Together with
Section~\ref{sub:centering} these costs give $\epsilon_{\mathrm{pre}}$.

\emph{At the split the temporary block rejection ends.} Both copies
of~\eqref{eq:decryption} use the real exact exclusion list. No argument based
on~\eqref{eq:collision} is applied after release.

\section{What the recipients can compute}\label{sec:recipients}

We now reduce the last, extended-rejection experiment to a BB84 game. It is important to
do so \emph{without conditioning the input state on a successful adaptive choice}.

Let $x,\theta\in\{0,1\}^L$ be independent and uniform. Given only
$|x^\theta\rangle$, the splitter can generate the rest of the pre-split
experiment. In the targeted
request sample a fair $t$ and two independent seeds $k_0,k_1$. For $j'\in\{0,1\}$ put
\[
c_{j'}=m_{j'+t}+\operatorname{Stream}_\ell(k_{j'}),\qquad
Z_b=(b+t)\|k_{b+t}.
\]
Subscripts involving bits use addition modulo two. This gives exactly
Section~\ref{sub:changes} with $s=b+t$. The two ciphertext components are independent of
$b$ given these coins and the request. The splitter uses uniform $w,v$ and the supplied
body. None of $\theta,x,b$ is needed classically for this simulation. In particular no
target block is decrypted by the splitter. It can simulate all other blocks with either
root at each output bit.

Let $A_0$ be the invertible $z\times z$ matrix whose first row is $e_1$ and whose $j'$-th
row for $j'>1$ is $e_{j'}+(Z_0+Z_1)_{j'}e_1$. The first bit of $Z_0+Z_1$ is one, so
$A_0(Z_0+Z_1)=e_1$ as a column. Adding the same first-row multiples twice undoes the
transformation. Conditional on the preparation data, the uniform $R$ can be sampled by
setting
\[
A_0 R=\begin{pmatrix} r\\R'\end{pmatrix}
\]
with $r$ a uniform $L$-bit row and $R'$ an independent uniform $d\times L$ matrix. The
pads satisfy
\begin{equation}\label{eq:pads}
\begin{aligned}
A_0(\kappa+w+Z_0)&=(\beta,R'x),\qquad \beta=b+r x,\\
\tau&=v+Sx+h_\alpha(P).
\end{aligned}
\end{equation}
Here $rx$ is the binary inner product. Equivalently choose $\beta$ uniformly
independently of everything, reveal a fresh uniform $r$ after the split and define
$b=\beta+rx$. The pre-split decision to count this trial has no dependence on the new
mask. The distribution agrees with that of independent uniform $b,r$ for each $x$. Unused
variables in a stopped trial can be supplied independently.

Each recipient also receives the splitter's relevant classical simulation data,
including both seeds, $t$, the pair descriptions, all other needed keys and
records, $S,\alpha,R',\beta$, and the classical history. These can be generated by the splitter
independently of the mask, with classical outcomes of the splitting process included in
the split registers. The only further inputs for reconstructing the actual game are
\begin{equation}\label{eq:release}
\theta,\qquad r,\qquad \lambda_x=(Sx,R'x)\in\{0,1\}^{a+d},
\qquad O_x|y,c\rangle=|y,c+[y=x]\rangle .
\end{equation}
In particular,~\eqref{eq:pads} supplies both pads, and Section~\ref{sec:keys} supplies
the full retained key for \emph{every} mask given this data. The selected root choices
are not appended to the mask-independent history. They are reconstructed locally from the
six fields. All bits of the actual key, including its descriptions away from the target,
are accounted for.

Ordinary post-split encryption, including an accidental collision at the target nonce,
can be done using this key. For the exact decryption service, change to the appropriate
basis, compute the target equality flag with $O_x$, use it only for user $i$ and the
exact target header, and uncompute it with $O_x$. The other exclusions are classical
records known to the simulator. Restore the basis. This implements~\eqref{eq:decryption}
and its inverse with at most two calls to $O_x$, including in superposition. Giving the
parties this equality oracle also allows them to use it outside this simulation, subject
to the query count in the proof. A recipient that has the whole body could find $x$ with
certainty. No estimate here assumes that its individual equality queries miss.

Both recipients add $\beta$ to their answers, so the goal is now to both predict $rx$. On
any trial stopped fairly, both predict the same independent fair bit. This realizes
the test probability exactly in the unconditional game, including when the request was
never made or the pirate chose a different index. The splitter can discard the BB84 input
in such a branch. On continuing trials it can pass along all classical information
required for the other-bit disclosure, since it generated the other challenges itself.
The extra data~\eqref{eq:release} apart from $r$ is independent of the mask. This fact
will allow coherent evaluation at different masks.

\section{Simultaneous recovery of the whole string}\label{sec:recovery}

We prove the needed information-theoretic statements from finite-dimensional linear
algebra. A local measurement can always be described on an enlarged local space by
orthogonal projectors. For a circuit, retain all coins and measurement results in
orthogonal auxiliary registers, implement its gates coherently, and conjugate the final
output projectors by that circuit. Their probabilities agree with those of the original
measurement. Additional registers start in a fixed state. For finite families of choices
one may pad to the same space. This also supplies reflections and controlled versions for
the proof. Purifying any shared state adds an untouched reference, which can be assigned
to one party.

\subsection{BB84 without equality calls}\label{sub:monogamy}

In the search game both parties must return $x$ after learning $\theta$. Without the
extra leak and oracle in~\eqref{eq:release}, the joint probability is at most
\begin{equation}\label{eq:monogamy}
p_*=\left(\frac{1+1/\sqrt2}{2}\right)^L .
\end{equation}
To prove this, start with $2^{-L/2}\sum_y|y\rangle|y\rangle$ and let the splitter operate
on the second half. Measuring the first half in basis $\theta$ yields a uniform $x$ and
prepares $|x^\theta\rangle$ on the second half if performed first, by reality of the
basis. The two operations commute because they act on separate registers. We may
therefore fix one joint state before the basis is picked. It includes any classical data
made by the splitter.

With local projectors $B_x^\theta,C_x^\theta$, define
\[
P_\theta=\sum_x |x^\theta\rangle\langle x^\theta|
                   \otimes B_x^\theta\otimes C_x^\theta .
\]
This is a projection. For $\theta,\phi$ at Hamming distance $j$, enlarge $P_\theta$ by
omitting Charlie's check and $P_\phi$ by omitting Bob's. The product of the enlarged
projections is block diagonal on the orthogonal spaces labeled by
$B_x^\theta\otimes C_y^\phi$. Its norm is bounded by
$\max_{x,y}|\langle x^\theta|y^\phi\rangle|\le 2^{-j/2}$, since each differing basis
contributes $1/\sqrt2$. Multiplication on the outside by $P_\theta,P_\phi$ recovers their
product. Hence $\|P_\theta P_\phi\|\le 2^{-j/2}$.

Forming the row operator $V$ with blocks $P_\theta$, we obtain
$\|\sum_\theta P_\theta\|=\|VV^\dagger\|=\|V^\dagger V\|$ by the squared operator norm
identity. The last matrix has blocks $P_\theta P_\phi$. Partition it by
$\phi=\theta+\xi$. Each part is a block permutation with norm bounded by the maximum
block norm, by summing squared output norms. By the triangle inequality the total norm is
at most $\sum_\xi 2^{-|\xi|/2}=(1+1/\sqrt2)^L$. Dividing by $2^L$
proves~\eqref{eq:monogamy} for any splitter.

With a shared $(a+d)$-bit leak after the split, a no-leak strategy can use a common
uniform guess for it. Exactly the right guess has probability $2^{-(a+d)}$ on every
instance. Thus even an arbitrary classical leak of this length raises the upper bound to
at most
\begin{equation}\label{eq:leak}
p_{\mathrm{leak}}=2^{a+d}p_* .
\end{equation}
The simulated splitter does not receive the leak. Its own prior classical data is already
included in~\eqref{eq:monogamy}.

\subsection{Local equality queries on entangled inputs}\label{sub:search}

Let the two search algorithms use at most $u,v$ equality calls respectively, including
any controlled calls. Their probability of both returning $x$ satisfies
\begin{equation}\label{eq:search}
\sqrt{p_{\mathrm{search}}}
\ \le\ (1+2u)(1+2v)\sqrt{p_{\mathrm{leak}}} .
\end{equation}
For one party, consider its local linear map to the component of the final state whose
output is $x$. Expand the map as the one with every equality call replaced by the
identity, plus one summand for each call. In summand $j$ use an identity-oracle prefix,
then $O_x-I$, then the real suffix followed by the final success projector. This is an
exact telescoping expansion. The difference has norm at most two and vanishes unless the
query label is $x$. Thus that summand factors as a map of norm at most two following the
projection onto query label $x$ in the identity-oracle computation just before call $j$.
The zeroth summand uses the final output-$x$ projection of the identity-oracle
computation with factor one.

Tensor the two expansions on the actual shared state. For any pair of summands the two
projections are success projections of a pair of \emph{oracle-free local strategies}.
Each outputs the indicated query label or its final answer, without being told $x$. Each
pair therefore has mean squared projected norm at most~\eqref{eq:leak}. Taking the norm
in the direct sum of instance spaces weighted by square roots of their probabilities
gives the root mean square. The triangle inequality there gives~\eqref{eq:search} with
sums of local factors $1+2u$ and $1+2v$. This argument needs neither independence of
recipients nor a bound on either marginal success.

\section{A common parity mask with exact decryption}\label{sec:parity}

We derive a query-sensitive form of simultaneous Goldreich--Levin. The synchronized
products and the inverse used here are based on Coladangelo, Liu and
Xie~\cite[Sections~5--7]{clx}. The following derivation proves the bound used here including
its dependence on equality calls. These calls depend on $x$, so a search bound that
simply drops them would not suffice.

Fix the mask-independent instance, including $x$ for purposes of analysis only. Let Bob's
and Charlie's binary output reflections for mask $r$ be $V_r,W_r$, with eigenvalue $+1$
for answer zero. They are given by running the corresponding circuit, applying the answer
sign and inverting the circuit. By Section~\ref{sec:recipients} each uses at most $4Q$
equality calls, including for controlled evaluation. The physical circuits need only
their local inputs and oracle in~\eqref{eq:release}. On branch registers for fair stops
the answer uses the common fair prediction instead. Let $\psi$ be the purified split
state with initialized local workspace. Write $\langle A\rangle$ for its expectation
averaged over instances, and use blockwise operators if the instance varies. Define
\[
\begin{aligned}
B&=\mathbb E_r(-1)^{rx}V_r\otimes I,\qquad
C=\mathbb E_r(-1)^{rx} I\otimes W_r,\qquad
J_0=\mathbb E_r V_r\otimes W_r,\\
U&=(B+C)/2,\qquad V_0=(B-C)/2,\qquad D_1=(I-J_0)/2 .
\end{aligned}
\]
Here the signs in $B,C$ describe success amplitudes, with no classical access to the
hidden string. For signs $s,t\in\{\pm1\}$ the effects
\[
(I+sB+tC+stJ_0)/4
\]
are positive by expanding the average of the two local spectral projectors for
correctness signs $s,t$. Consequently $D_1\pm V_0\succeq0$, and for joint parity success
$p$ we have
\begin{equation}\label{eq:parity}
\Delta=2p-1=\langle U-D_1\rangle .
\end{equation}
For $\gamma>0$ put $\lambda=1/(1+2\gamma)$ and
\[
F=\gamma(D_1+\gamma I)^{-1}
   =(1-\lambda)\sum_{\ell\ge0}\lambda^\ell J_0^\ell .
\]
This series converges in norm because $\|J_0\|\le1$ and $\lambda<1$. With
$A_1=D_1+\gamma I$ the nonnegative square $(U-A_1)A_1^{-1}(U-A_1)$ gives
$UA_1^{-1}U\succeq 2U-A_1$. Also
\[
\begin{pmatrix}D_1&V_0\\V_0&A_1\end{pmatrix}\succeq0.
\]
Indeed, before adding $\gamma I$ to the lower block the sum and difference coordinates
diagonalize it to $D_1\pm V_0$. Test on $(w,-A_1^{-1}V_0 w)$ to get
$V_0 A_1^{-1}V_0\preceq D_1$. The mixed terms in $(U+V_0)F(U-V_0)$ have purely imaginary
expectation because they are negatives of adjoints. This proves
\begin{equation}\label{eq:lower}
\operatorname{Re}\langle BFC\rangle
 \ge \gamma\langle 2U-2D_1-\gamma I\rangle
 =\gamma(2\Delta-\gamma).
\end{equation}
For the upper bound, fix $\ell$ masks $t_1,\ldots,t_\ell$ and write
$P_B=V_{t_\ell}\cdots V_{t_1}$ and $P_C=W_{t_\ell}\cdots W_{t_1}$. For independent
uniform $t_j$ the mean of $P_B\otimes P_C$ equals $J_0^\ell$, by averaging one factor at
a time. Each party has a search circuit that starts a mask register at zero, applies all
Hadamards, its mask-controlled reflection, and all Hadamards again. The amplitude map at
output $x$ is exactly $2^{-L}\sum_r(-1)^{rx}V_r$ or its Charlie counterpart, by the
entries of the tensor Hadamard. The two mask registers in these search circuits are
separate.

Consider the joint procedure in which Bob applies $P_B$ before his search
circuit, while Charlie runs his search circuit directly. Multiplying the
residual state by $P_C$ on Charlie's side preserves its norm.
The resulting joint success component is exactly
\[
B(P_B\otimes P_C)C\psi .
\]
The success probability prior to this norm-preserving multiplication uses only
$4Q(\ell+1)$ and $4Q$ equality calls. By~\eqref{eq:search} and the inequality
$|\langle\psi,w\rangle|\le\|w\|$ for unit $\psi$, its mean overlap in absolute value is
at most
\[
(1+8Q(\ell+1))(1+8Q)\sqrt{p_{\mathrm{leak}}} .
\]
This uses the inequality between mean and root mean square, so entanglement and
instance-dependent success amplitudes are included. Taking the average over the masks and
then the geometric sum gives
\begin{equation}\label{eq:upper}
|\langle BFC\rangle|
    \le (1+8Q)^2\left(1+\frac1{2\gamma}\right)
            \sqrt{p_{\mathrm{leak}}} .
\end{equation}
The mean of $\ell$ is $\lambda/(1-\lambda)=1/(2\gamma)$ by summing geometric tails. This
is a sum of finite-circuit inequalities. No unbounded or exponentially long process is
run by the computational reduction.

Finally $(1+1/\sqrt2)/2<7/8$ and $(7/8)^6<1/2$. With the specified
$L$,~\eqref{eq:monogamy}--\eqref{eq:leak} give $\sqrt{p_{\mathrm{leak}}}\le 2^{-4n}$.
Choosing $\gamma=2^{-n}$ and combining~\eqref{eq:parity}--\eqref{eq:upper} yields
\[
p-\tfrac12\le \frac\gamma4+
      \frac{(1+8Q)^2}{4\gamma}
             \left(1+\frac1{2\gamma}\right)2^{-4n}
      =\epsilon_{\mathrm{bit}}.
\]
This is the joint terminal bound with the released keys, other bits and exact post-split
oracle. In particular it does not follow from the secrecy of the classical transcript
alone.

\section{A single LWE input and the advantage multiplier}\label{sec:amplification}

Combining~\eqref{eq:centered},~\eqref{eq:changes}, the two statistical comparisons and
Section~\ref{sec:parity} gives
\begin{equation}\label{eq:combined}
p_{\mathrm{win}}-\tfrac12\le W\delta+\nu,\qquad
\nu=R_0(\epsilon_{\mathrm{pre}}+\epsilon_{\mathrm{bit}})+W\epsilon_g.
\end{equation}
Here $\delta$ is one \emph{signed} difference, for the block algorithm of
Section~\ref{sub:changes}. We now remove $W$ from its coefficient. This uses the
arbitrary-polynomial-row version of Plain LWE in Section~\ref{sec:parameters}.

With $b_0=4096W^2$, the reduction partitions the single input into $b_0$
disjoint $\mu$-row blocks $(A_j,y_j)$, draws independent uniform
$s_j'\in\mathbb Z_q^n$, and forms the shifted blocks
\[
(A_j,y_j+A_js_j').
\]
Conditional on the original LWE secret $s$, the effective secrets $s+s_j'$ are
independent uniform with a law independent of $s$, and the row matrices and errors are
independent. This proves independence even after forgetting $s$. Under uniform input the
shifts preserve independent uniform outputs conditional on the matrices and shifts. The
reduction has one classical input and no other challenge source.

For each block independently, with probability $1/2$ run $D_0$ on that block. Otherwise
run $D_0$ on a locally generated uniform block and complement the result. These are
independent Bernoulli trials of parameter $p=1/2+\delta/2$ on LWE, and $1/2$ on uniform.
With $Y$ their sum, let $D$ accept with probability
\[
g(Y/b_0),\qquad
g(x)=\max\{0,\min\{1,\,1/8+6W(x-1/2)\}\}.
\]
The sampling probability is dyadic since $b_0$ is a power of two. All executions
including this last sampling step take worst-case polynomial time. There is no prior
lower bound on the gap.

Here is an exact finite bound for that decision rule. Write $F_0(p)=\mathbb E[g(Y/b_0)]$.
Differentiating its binomial polynomial, using $j\binom{b_0}{j}=b_0\binom{b_0-1}{j-1}$
and the complementary identity, gives
\[
F_0'(p)=b_0\,\mathbb E\!\left[
    g((Z+1)/b_0)-g(Z/b_0)\right],\qquad Z\sim\operatorname{Bin}(b_0-1,p).
\]
This is nonnegative everywhere. For $1/2\le p\le 1/2+1/(8W)$ the affine argument at $p$
ranges from $1/8$ to $7/8$. Except with probability at most
\[
\frac{1024W^2}{b_0-1}<\frac13,
\]
we have $|Z/(b_0-1)-p|\le1/(64W)$. Indeed the variance of the fraction is
$p(1-p)/(b_0-1)\le 1/(4(b_0-1))$, by independence, and it is at least the squared
threshold times the probability of exceeding the threshold. Both adjacent grid points
then differ from $p$ by at most $1/(64W)+1/b_0<1/(48W)$. The two values are unclipped
since $6W/(48W)=1/8$. On that event the slope in the derivative formula is exactly $6W$,
so $F_0'(p)\ge4W$ on the stated interval. Consequently for $\delta\ge0$
\[
F_0(1/2+\delta/2)-F_0(1/2)
      \ \ge\ \min\{2W\delta,1/2\}.
\]
For $0\le\delta\le1/(4W)$ integrate the derivative, and above that point use
monotonicity. Thus the LWE advantage dominates $\min\{W\delta,1/2\}$. When
$\delta<0$,~\eqref{eq:combined} already gives the bound with just $\nu$. In all cases
$p_{\mathrm{win}}-1/2\le1/2$. Applying these facts to~\eqref{eq:combined}
proves~\eqref{eq:theorem}, \emph{with $K=1$ and no extra amplification error}.

This conversion uses $4096W^2$ runs of $D_0$ and budgets $\mu$ rows per run.
Each invocation uses an independently shifted row block or a locally generated
uniform input. The multiplier $K=1$ is for advantage against one classical Plain LWE
matrix with a single secret and a polynomial row count depending on the adversary.
It does not give a one-run reduction with the same running time as the pirate.
Neither runtime nor sample overhead is constant.

The random position and all row counts depend only on ordinary circuit size
bounds. Key generation and the real oracle have no dependence on those bounds
except that a lookup takes time polynomial in the actual recorded history.

\subsection{An example of the cost}

Evaluating these bounds at $n=256$, $N=T=1024$, $Q=E=4096$, and $M=2^{20}$ gives
$d=18{,}912{,}768$, $L=113{,}490{,}432$, $W=2^{104}$ and $m=2^{230}$. A key takes about
$1.04\cdot10^{25}$ bits. The additive term $\nu$ in~\eqref{eq:combined} is less than
$2^{-81}$, as checked using integer upper bounds for the square root and exponential in
the accompanying verifier. This example illustrates the asymptotic nature of the
construction. The sizes are impractical, and the bound on $\nu$ alone gives no concrete
estimate of LWE security.

\section{Private-key batch consequences}\label{sec:batch}

\subsection{Ordinary indistinguishability before release}

As an additional consequence, consider a pirate making the same adaptive requests and
guessing \emph{before} any tested keys are released, when all challenge encryptions use
the left messages or all use the right messages according to a single fair bit. Denote
its probability of guessing correctly by $p_{\mathrm{lr}}$. It retains~\eqref{eq:decryption}
throughout. Then for a distinguisher $D'$ with $4096(TW)^2\mu$ rows,
\[
p_{\mathrm{lr}}-1/2 \le \operatorname{Adv}^{\mathrm{LWE}}_{D'}+T\nu .
\]
To prove this, we draw $j$ uniformly from $[T]$ and embed the left/right
adversary into the independent-bit game by requesting equal pairs of right
messages before $j$, the original pair at $j$, and equal pairs of left messages
thereafter. Every challenge still has an exact exclusion. At the split we
designate $j$ and send the pre-release guess to both recipients to copy. If $j$ was never
reached, score fairly by sending a common independent fair guess for an existing index. A
schedule with no challenges can be padded by a dummy challenge on a fresh user before
fixing the analysis bounds.

Let $a_j$ be the probability of output one when the first $j$ requests use right messages
and all subsequent requests use left messages. For a fixed $j$ the resulting joint excess
is $(a_j-a_{j-1})/2$, since the two runs coincide if request $j$ is never reached. This
uses only the prefix up to the pirate's guess, so no extra challenge-pair information
provided at release affects it. The average excess is
$(a_T-a_0)/(2T)=(p_{\mathrm{lr}}-1/2)/T$. Applying~\eqref{eq:combined} to this
strategy, multiplying by $T$, and invoking the decision rule of
Section~\ref{sec:amplification} with $TW$ in place of $W$ yields the bound,
since the concentration argument carries over verbatim. This separate corollary gives no tested
keys to the pre-release guesser. The two-recipient theorem with key release
is~\eqref{eq:theorem}.

\begin{samepage}
\subsection{Duplicating an independent vector}

For any nonempty chosen subset the other-bit disclosure in Section~\ref{sec:experiment}
lets the two parties convert simultaneous correct parity answers to correct pivot
answers. This includes an adversary that writes both complete answer vectors before being
scored on a random subset. For a fixed $t\ge1$ let $p_{\mathrm{all}}$ be the probability both
vectors are correct. For a uniform nonzero binary row $u$ of length $t$, the parity
answers from two output vectors are both correct if $u$ annihilates both error vectors.
On a correct trial the probability is one. On any other trial it is at least
\[
c_t=\frac{2^{t-\min(2,t)}-1}{2^t-1}
\]
because two linear constraints cut the vector-space dimension by at most two. Thus
$c_t+(1-c_t)p_{\mathrm{all}}$ is bounded by the parity score. For a strict bounded-time
implementation draw $n$ independent $t$-bit rows, take the first nonzero one and use
$e_1$ on total failure. The latter costs at most $2^{-nt}$. The row can be chosen
privately at the split, with its first nonzero entry as pivot, and the original vector
algorithms need never see the extra bits. This yields
\[
p_{\mathrm{all}}\le\frac{1/2-c_t+\operatorname{Adv}^{\mathrm{LWE}}_D+
                             \nu+2^{-nt}}{1-c_t}.
\]
At $t=2$ simply taking the first component gives
$1/2+\operatorname{Adv}^{\mathrm{LWE}}_D+\nu$, tight up to the security terms since each
recipient can decode one honest ciphertext and repeat its bit twice. No optimal
full-vector exponent for general $t$ is claimed. The main result of Part~I
is~\eqref{eq:theorem} for the games in Section~\ref{sec:experiment}.
\end{samepage}

\clearpage
\part*{Part II: Reusable Public-Key Unclonable Encryption with Adaptive Decryption}
\addcontentsline{toc}{part}{Part II: Reusable Public-Key Unclonable Encryption with Adaptive Decryption}

\section{Public-key statement and security experiment}\label{sec:pk-statement}

We now turn to the public-key setting. A single classical public key $pk$ allows
any party to generate fresh quantum ciphertexts for any polynomial number of
ordinary encryptions, while one protected challenge resists simultaneous
decryption by two entangled recipients even under adaptive decryption before and
after secret-key disclosure.

\begin{theorem}[Public-key reusable unclonable encryption with adaptive decryption]\label{thm:pk-main}
Fix any positive polynomial message length $\ell=\ell(n)$, where $n=\lambda$.
Under quantum hardness of the single plain decision-LWE family specified in
Section~\ref{sec:pk-lwe}, there is a classical-key public encryption scheme for
$\{0,1\}^\ell$ with quantum ciphertexts and classical plaintext outputs whose
correctness error is negligible, whose key sizes are polynomial in $(n,\ell)$
independent of any encryption or query budget, and in which every QPT strategy in
the experiment below satisfies
\[
\Pr[\widehat b_B=\widehat b_C=b]\ \le\ \tfrac12+\operatorname{negl}(n).
\]
The bound holds both for the consumed-input decryption channel
(Sections~\ref{sec:pk-statement}--\ref{sec:pk-composition}) and for the
ciphertext-register-preserving, reversible XOR unitary~\eqref{eq:pk-unitary}
acting on superpositions of headers, payloads, and answer registers
(Section~\ref{sec:pk-coherent}), including local post-separation queries after
both recipients receive the actual classical secret key $sk$.
\end{theorem}

The construction in Part~II builds both the one-time quantum payload code and
the classical receiver-opening mechanism directly from the single decision-LWE
family in Section~\ref{sec:pk-lwe}, without invoking a prior unclonable or
receiver-noncommitting encryption primitive, an external proof system, a random
oracle, obfuscation, or any reference string outside $pk$.

\subsection{Public-key experiment}

\begin{enumerate}
\item The challenger runs classical setup and gives $pk$ to the adversary. Its
first stage may make adaptive decryption queries and local public encryptions,
and then names two classical messages $m_0,m_1\in\{0,1\}^\ell$ while retaining
arbitrary quantum memory.
\item The challenger samples a fair bit $b\leftarrow\{0,1\}$ and honestly
encrypts $m_b$. The challenge consists of a classical header $h_*$ and a quantum
register in a pure state $|\psi_*\rangle$ conditional on the encryption coins.
It delivers $(h_*,|\psi_*\rangle)$ to the first stage, retains a classical
description from the coins, and continues providing decryption with the exact
replay test below.
\item The first stage outputs a bipartite quantum state to Bob and Charlie, who
both receive $(pk,sk)$. They may share prior entanglement under the QPT
convention of Section~\ref{sec:experiment}, compute locally, encrypt, and query
separate stateless copies of the tested decryption service. They cannot
communicate or share mutable oracle state. Each outputs one bit
$\widehat b_B,\widehat b_C\in\{0,1\}$, and they win jointly if
$\widehat b_B=\widehat b_C=b$. All query bounds are arbitrary polynomials not
given to setup.
\end{enumerate}

In the \emph{consumed-input decryption channel}
(Sections~\ref{sec:pk-statement}--\ref{sec:pk-composition}), a query is an
arbitrary, possibly entangled quantum input: the channel measures the classical
header in its canonical binary encoding, consumes the submitted payload system,
returns a classical plaintext or $\bot$, and leaves all unsubmitted reference
registers untouched with the caller. There is no access to private workspace,
inverse isometries, or a chosen purification of randomized measurements. Before
the challenge, decryption is ordinary decryption. Afterward, on $h=h_*$ the
channel first measures the binary projective test
\[
P_*=|\psi_*\rangle\langle\psi_*|,\qquad I-P_* .
\]
On outcome $P_*$ it returns $\bot$; on outcome $I-P_*$ it applies ordinary
decryption to the post-measurement state. On every $h\ne h_*$ it applies ordinary
decryption in full, with a single rejection symbol $\bot$. The challenger
implements the projection $P_*$ by inverting the recorded pure preparation.
All queries with related headers and all queries carrying the exact header $h_*$
are permitted. Specifically, the experiment excludes only the rank-one ray
$|h_*\rangle\langle h_*|\otimes |\psi_*\rangle\langle\psi_*|$, not the entire
$h_*$ header block: an orthogonal valid payload under $h_*$ is decrypted.

As noted in the introduction, this specifies an explicit classical-message
unclonable indistinguishability game with adaptive decryption and exact
pure-ciphertext replay exclusion, rather than claiming equivalence to every
quantum CCA2 framework~\cite{bz13,agm18,bghmsvw23}. After disclosure
of $sk$, ordinary decryption is locally computable and the header's Clifford
table is recoverable by both receivers; the theorem protects simultaneous
recovery of $b$ rather than post-disclosure secrecy of that table. Ordinary
single-receiver indistinguishability prior to key release follows as a direct
byproduct in Section~\ref{sec:pk-composition}.

\subsection{Why the classical and quantum reductions are coupled}

Three structural obligations drive the construction:
\begin{itemize}
\item A header encrypting zero followed by the real key merely explains zero;
correctness alone cannot produce a receiver opening of a supplied nonzero
Clifford table.
\item Switching an unexposed branch of a dual-branch encryption allows
branch-independent pre-separation simulation only if \emph{every other accepted
header}---including adversarially crafted malformed headers---decodes
identically under both branches. Sections~\ref{sec:pk-header}--\ref{sec:pk-pre-sim}
give an explicit public check and prove this computational consistency without
relying on an external proof system.
\item Even with a consistent classical header mechanism, queries carrying the
protected header $h_*$ cannot be delegated to a classical CCA oracle.
Section~\ref{sec:pk-clifford} proves pre-separation Clifford ciphertext
integrity on $h_*$, while Section~\ref{sec:pk-two-player} and
Section~\ref{sec:pk-coherent} bound the post-separation two-player game with
exact replay feedback.
\end{itemize}

\section{Polynomial-modulus LWE parameters and basic lemmas}\label{sec:pk-lwe}

In Part~II, all symbols are local to Part~II unless otherwise noted. Write
$\mathbb Z_q$ for integers modulo $q$, $\|x\|_{\mathbb T}=\min_{j\in\mathbb Z}|x-j|$
for circular distance on $\mathbb R/\mathbb Z$, and $[D]=\{0,\ldots,D-1\}$. We
fix the dyadic base $P$ as the smallest power of two not below
$\max(1024,\ell+2n)$, and set
\[
\begin{aligned}
 N&=\ell+2n,& h_{\mathrm{len}}&=4N^2+2N,& d&=n+1,\\
 q&=P^{128},& m&=d\log_2 q+4n,& E&=P^2,\\
 J&=P^4,& K&=J^2=P^8,& g&=P^9,\\
 \Delta&=q/g,& H&=P^{36},& Z&=P^{46}.
\end{aligned}
\]
Here $h_{\mathrm{len}}$ is the bit length of a signed Clifford tableau carried by
a header and $K$ is a denominator bound. For any fixed polynomial $\ell(n)$,
$P<2\max(1024,\ell+2n)$ and hence $q=P^{128}=\operatorname{poly}(n)$. One may
fix a polynomial capacity and injectively encode shorter messages within it.

\textbf{Decision-LWE hypothesis.} For every polynomial column count $M$, the
distributions $(T,s^t T+e^t)$ and $(T,u^t)$ are computationally indistinguishable
against QPT distinguishers, where $T\leftarrow\mathbb Z_q^{n\times M}$,
$s\leftarrow\mathbb Z_q^n$, $u\leftarrow\mathbb Z_q^M$ are uniform and
independent, and the coordinates of $e\in\mathbb Z^M$ are independent discrete
Gaussians with mass proportional to $\exp(-\pi x^2/n^2)$. No auxiliary hints,
circular samples, or structured lattices are assumed, and no reduction to a
separate worst-case lattice family is claimed.

Truncating errors to $[-E,E]$ incurs negligible statistical distance: beyond $E$,
each tail is bounded by a geometric series with first term at most
$\exp(-\pi E^2/n^2)$ and ratio at most $\exp(-2\pi E/n^2)$, while the normalizer
is at least $1$. Finite sampling to additive precision $2^{-n^2}/(2E+1)^2$ on a
grid (evaluating $\exp$ via range-reduced Taylor series and $\pi$ via Machin's
identity $16\arctan(1/5)-4\arctan(1/239)$) runs in polynomial time, and capped
rejection from finite intervals adds negligible statistical error across
polynomially many uses.

\begin{lemma}[Small projection, binary-sum hiding, and short relations]\label{lem:pk-lwe-basic}
Under the decision-LWE hypothesis above:
\begin{enumerate}
\item \emph{Small projection.} A matrix
\[
A=\begin{pmatrix}T\\-s_0^t T+e^t\end{pmatrix}\in\mathbb Z_q^{d\times M},
\qquad u=(s_0,1),\qquad u^t A=e^t\pmod q,
\]
with independent error vectors $s_0\in\mathbb Z^n$ and $e\in\mathbb Z^M$, is
computationally indistinguishable from uniform in $\mathbb Z_q^{d\times M}$ when
$u$ is withheld.
\item \emph{Hiding one binary sum.} For uniform $A\in\mathbb Z_q^{d\times m}$ and
independent uniform $r\in\{0,1\}^m$, the statistical distance between $(A,Ar)$
and $(A,\mathrm{unif})$ is at most $\tfrac12\sqrt{q^d 2^{-m}}=2^{-2n-1}$.
Consequently, $Ar+\Delta b e_d$ computationally hides $b\in\{0,1\}$ for a
small-projection matrix $A$ with its secret $u$ withheld, where $e_d$ is the
$d$-th unit column.
\item \emph{Short relations.} Given uniform $T\in\mathbb Z_q^{n\times m}$ (and
any auxiliary data efficiently generated from $T$ with fresh coins), no QPT
algorithm outputs a nonzero integer vector $v\in\mathbb Z^m$ with
$Tv=0\bmod q$ and $\|v\|_\infty\le Z$ except with negligible probability.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Starting from $2n$ initial LWE columns, we select $n$ whose top matrix $T_0$
is invertible modulo $2$; summing over nonzero binary left null vectors bounds
the failure probability by $2^{-n}$. Since $q$ is a power of two, invertibility
lifts modulo $q$. For the remaining columns $(T_1,y_1)$ (with initial bottom row
$y_0$ on $T_0$), the reduction outputs $T=T_0^{-1}T_1$ and bottom row
$y_1-y_0 T$. Since column selection inspects only the public top entries, the
remaining errors stay independent, yielding $A$ with $s_0$ equal to the selected
initial errors; in the uniform case the bottom row is independent uniform.

(2) Distinct binary vectors $r\ne r'$ differ by $\pm 1$ in some coordinate, which
is a unit modulo $q$, so $\Pr_A[Ar=Ar']=q^{-d}$. Hence the mean squared $\ell_2$
distance of the conditional law of $Ar$ from uniform is at most $2^{-m}$, and
Cauchy--Schwarz gives total variation at most $\tfrac12\sqrt{q^d 2^{-m}}=2^{-2n-1}$.
Switching a small-projection matrix to uniform via~(1), changing $b$, and
switching back proves computational hiding.

(3) Given a purported supplier on $T$, we run it and test whether an independent
challenge bottom row $y^t$ satisfies $|y^t v\bmod q|\le mEZ$ in centered residues.
For an LWE row this holds with probability $1-\operatorname{negl}(n)$. For a
uniform row, $y^t v\bmod q$ is uniform over multiples of
$g_v=\gcd(q,v_1,\ldots,v_m)\le Z$, hitting $[-mEZ,mEZ]$ with probability at most
$(2mEZ+Z)/q<1/2$. Decision-LWE bounds the supplier's success probability.
\end{proof}

Throughout Part~II we use $d\le P$, $m,h_{\mathrm{len}}\le P^3$, and
$\log_2 q\le P^2$, so all matrices and public hashes have strictly polynomial
size.

\section{Classical header and payload-independent receiver opening}\label{sec:pk-header}

In this section the carried key is an arbitrary string $k\in\{0,1\}^{h_{\mathrm{len}}}$.
All fixed-size objects carry canonical residue serializations, and matrix
equations are modulo $q$ unless noted otherwise.

\textbf{Setup.} Sample errors on $[-E,E]$ using the finite grid of
Section~\ref{sec:pk-lwe}. For a uniform finite interval draw the minimum
number of bits, rejecting out-of-range values for at most $n^2$ trials,
then use the first legal value on exhaustion. Each trial succeeds with
probability at least $1/2$. Independently for each $i\in[h_{\mathrm{len}}]$, generate two
small-projection matrices $A_{i0},A_{i1}\in\mathbb Z_q^{d\times m}$ as in
Lemma~\ref{lem:pk-lwe-basic} with projection columns $u_{i0},u_{i1}$, and set
\[
M_i=\begin{pmatrix}A_{i0}&0&\Delta e_d\\ 0&A_{i1}&\Delta e_d\end{pmatrix}
\in\mathbb Z_q^{2d\times(2m+1)}.
\]
Draw independent fair selectors $\theta_i\leftarrow\{0,1\}$ and keep
$sk=(\theta_i,u_{i\theta_i})_{i}$ as the receiver secret. The public key $pk$
contains all $M_i$ together with an independent uniform affine map given by
$F\in\mathbb Z_q^{d\times L}$ and $v\in\mathbb Z_q^d$, acting on the
concatenated canonical bit representation $x\in\{0,1\}^L$ of all columns
$C_i\in\mathbb Z_q^{2d}$ and matrices $U_i\in\mathbb Z_q^{2d\times d}$ in fixed
order:
\[
L=2h_{\mathrm{len}}d(1+d)\log_2 q\le P^9,\qquad
W(x)=Fx+v,\qquad
e(x)_j=\left\lfloor H\,\frac{[W(x)_j]_q}{q}\right\rfloor\in[H],
\]
where $[\cdot]_q\in[q]$ is the nonnegative residue. The map $(F,v)$ is public
and fixed for the lifetime of $pk$, with no oracle programming during use.

\textbf{Header encryption.} Draw independent binary vectors
$r_{i0},r_{i1}\leftarrow\{0,1\}^m$ and set $w_i=(r_{i0},r_{i1},k_i)^t$,
$C_i=M_i w_i$. For one trial, sample independent matrices $Y_i$ with $d$ columns,
first $2m$ rows uniform in $[Z]$, and last row uniform in $\mathbb Z_g$. Set
\[
U_i=M_i Y_i,\qquad e=e(x),\qquad R_i=Y_i+w_i e^t,
\]
computing the last row of $R_i$ modulo $g$ and the first $2m$ rows over $\mathbb Z$.
Accept the trial if every nonlast entry of every $R_i$ lies in $[H,Z)$;
otherwise repeat with fresh $Y_i$ and the same $C_i$ for at most $n$ trials,
outputting a distinguished invalid header upon exhaustion. This header fails
the public check: both interfaces reject its entire payload space, including
in the tested service. Normal headers are $h=(C,U,R)$.

\textbf{Public check.} Verify dimensions, canonical encodings, entry ranges
($[H,Z)$ for the first $2m$ rows and $[g]$ for the last row of each $R_i$), and
for every $i$:
\begin{equation}\label{eq:pk-header-eq}
M_i R_i = U_i + C_i e(x)^t \pmod q.
\end{equation}
Reducing the last row modulo $g$ preserves~\eqref{eq:pk-header-eq} because
$g\Delta=q$. Any failure causes rejection without using $sk$.

\textbf{Reading a bit.} For branch $a\in\{0,1\}$, let
$\phi_{ia}=u_{ia}^t C_{ia}/q\bmod 1$, where $C_{ia}\in\mathbb Z_q^d$ is half $a$
of $C_i$. Find a nearest point on $\mathbb R/\mathbb Z$ in
\[
\mathcal D=\{j/(gb)\bmod 1:\ 1\le b\le K,\ j\in\mathbb Z\}
\]
(breaking ties by least nonnegative representative), reduce its denominator to
lowest terms, and output $0$ if the largest power-of-two divisor of that reduced
denominator is at most $K$, and $1$ otherwise. This runs in polynomial time by
checking the nearest numerator for each $b\in\{1,\ldots,K\}$. Ordinary header
decryption evaluates branch $\theta_i$ at each position $i$; parsing the
resulting string as a Clifford table is a separate deterministic check.

For an honest ciphertext, $\phi_{ia}$ lies within $mE/q$ of $k_i/g\bmod 1$.
Distinct points in $\mathcal D$ have circular distance at least $1/(gK^2)$, and
$2mEgK^2/q\le 2P^{-98}<1$, so the nearest point is $k_i/g\bmod 1$, which reads
$k_i$ since $g>K$. Moreover, for any fixed $(F,v)$, every nonlast entry of $Y_i$
lies in $[H,Z-H]$ with probability at least $1-4mh_{\mathrm{len}}dH/Z\ge 1-4P^{-3}$,
which suffices for acceptance in one trial; hence $n$-trial exhaustion occurs
with probability at most $(4P^{-3})^n$.

\subsection{Joint sampler for one designated header}

Define an auxiliary sampler that generates $(pk,h_*)$ \emph{before learning $k$}
while retaining both secrets $(u_{i0},u_{i1})$ at every position $i$:
\begin{enumerate}
\item For each $i$, draw a fair bit $a_i\leftarrow\{0,1\}$ and form $C_i$ using
independent binary randomness so that half $0$ encrypts $a_i$ and half $1$
encrypts $1-a_i$.
\item Sample $e_*\leftarrow[H]^d$ uniformly and all $R_i$ independently uniformly
over their legal response ranges ($[H,Z)$ on the first $2m$ rows, $[g]$ on the
last row). Compute $U_i=M_i R_i-C_i e_*^t$ and $x_*=\operatorname{bits}(C,U)$.
\item Sample $W_*$ uniformly among vectors whose rounded bin vector equals $e_*$,
draw $F\leftarrow\mathbb Z_q^{d\times L}$ uniformly, and set $v=W_*-Fx_*$.
Output $pk$ and $h_*=(C,U,R)$.
\end{enumerate}
To open $h_*$ later to any supplied $k\in\{0,1\}^{h_{\mathrm{len}}}$, set
$\theta_i=a_i\oplus k_i$ and output $sk=(\theta_i,u_{i\theta_i})_i$. By
construction, $sk$ reads $k$ from $h_*$, and both halves were ordinary binary
encryptions at generation.

In the next lemma, independent sampling means that $k$ and its correlated
side information are jointly prepared independently of setup, efficiently
in the same uniform or advice model as the LWE assumption.

\begin{lemma}[Joint distribution of the opened designated header]\label{lem:pk-joint}
For any independently sampled $k\in\{0,1\}^{h_{\mathrm{len}}}$ (even given
efficiently generated side information correlated with $k$ alone), the real
tuple $(pk,h_*,sk)$ from setup and one encryption of $k$ is computationally
indistinguishable from the auxiliary sampler and its opening to $k$.
\end{lemma}

\begin{proof}
We begin in the real game where both halves of $C_i$ encrypt $k_i$, conditioning
on the matrices $M_i$ and witnesses $w_i$. For fixed $(F,v)$, let $p(F,v)$ be
the acceptance probability of a single trial. Over random $(F,v)$, the rounded
outputs $e(x),e(x')$ at any two distinct binary inputs $x\ne x'$ are independent
uniform in $[H]^d$ because $x-x'$ has a unit coordinate modulo $q$, $v$ supplies
an independent offset, and all $H$ bins have equal size $q/H$. Under a uniform
independent $e$, translating $Y$ by $w_i e^t$ maps allowed responses bijectively
onto preimages (including modulo $g$ on the last row), giving
\[
\mu=\mathbb E_{F,v}[p(F,v)]=(1-H/Z)^{2mh_{\mathrm{len}}d}\ge 1-2P^{-3}.
\]
For two independent trials $(Y,Y')$ under the same $(F,v)$, their acceptance
indicators have zero covariance over $(F,v)$ whenever their resulting inputs
$x,x'$ are distinct, so $\operatorname{Var}_{F,v}(p)$ is bounded by the
collision probability $\Pr[x=x']$. When the top $n\times m$ submatrix of $A_{00}$
has full binary rank (which fails with probability at most $2^{n-m}$), the top
$n$ entries of the first column of $U_0$ reduced modulo $2$ are uniform because
the nonlast entries of $Y_0$ are uniform modulo $2$; hence
$\mathbb E_{\mathrm{matrices}}\operatorname{Var}_{F,v}(p)\le 2^{-n}+2^{n-m}$.

Unbounded rejection for a fixed $(F,v)$ samples from the conditional trial law
given acceptance under the original uniform $(F,v)$ law, whereas sampling
$(F,v)$ and one trial \emph{jointly} conditioned on acceptance reweights the law
of $(F,v)$ by $p(F,v)/\mu$. By Cauchy--Schwarz, the expected total variation
distance between these two laws is at most
\[
\frac12\mathbb E\left|\frac{p(F,v)}{\mu}-1\right|
\le\frac{\sqrt{2^{-n}+2^{n-m}}}{2\mu},
\]
and the $n$-trial cap adds at most $(4P^{-3})^n$. In the jointly conditioned
law, one equivalently samples uniform $e_*$ and allowed $R_i$, defines
$U_i=M_i R_i-C_i e_*^t$, and samples $(F,v)$ uniformly conditional on $W(x_*)$
falling in the bins of $e_*$, which is precisely the formula $v=W_*-Fx_*$ above
and uses no witnesses for $C_i$.

Finally, we flip the encrypted bit in each unselected half $1-\theta_i$ one
position at a time. Since $u_{i,1-\theta_i}$ is absent from $sk$, we may replace
$A_{i,1-\theta_i}$ with a uniform matrix via Lemma~\ref{lem:pk-lwe-basic}(1),
flip the bit via Lemma~\ref{lem:pk-lwe-basic}(2), and restore the small-projection
matrix; the conditioned affine map is computed from public values and fresh coins. After $h_{\mathrm{len}}$
polynomial-size hybrids, the two halves encrypt opposite bits and the selected
half still encrypts $k_i$. Since the original selectors $\theta_i$ were
independent fair bits, setting $a_i=\theta_i\oplus k_i$ reproduces the sampler
and its opening identically.
\end{proof}

Lemma~\ref{lem:pk-joint} alone does not justify answering pre-separation queries
with a fixed branch selector; that requires consistency on all other accepted
headers, proved next.

\section{Consistency on other headers, including malformed inputs}\label{sec:pk-consistency}

We now analyze malformed non-designated headers in the joint sampler
distribution of Section~\ref{sec:pk-header}, even granting an efficient
algorithm \emph{both} secrets $(u_{i0},u_{i1})$ per position, the designated
header $h_*$, and all data preparing $(x_*,W_*)$ independently of $F$. For a fixed bit position $i$, abbreviate $M_i,C_i,U_i$ to $M,C,U$ and
consider the three length-$2d$ row tests
\[
p^t\in\big\{(gu_{i0}^t,0),\ (0,gu_{i1}^t),\ (u_{i0}^t,-u_{i1}^t)\big\}.
\]
Each annihilates the last column of $M$ modulo $q$, while every remaining entry
of $p^t M$ has centered representative bounded in magnitude by $gE$. Thus, for
any accepted header satisfying~\eqref{eq:pk-header-eq}, writing
$\alpha=p^t C/q\bmod 1$ and $U_j$ for the $j$-th column of $U$,
\begin{equation}\label{eq:pk-row-test}
\|p^t U_j/q+\alpha e(x)_j\|_{\mathbb T}\le\rho,
\qquad \rho=2mgEZ/q\le 2P^{-68}.
\end{equation}

\begin{lemma}[No bad phases on different commitment inputs]\label{lem:pk-phases}
For any QPT algorithm given both secrets, $h_*$, and the sampler prefix preceding
$F$, the probability that it outputs an accepted header with $x\ne x_*$ for
which any of the three row tests at any bit position has phase $\alpha$ at
circular distance greater than $1/H$ from every rational of denominator at most
$K$ is negligible.
\end{lemma}

\begin{proof}
Every phase $\alpha=p^t C/q\bmod 1$ lies on the $1/q$ grid. The reduction first
guesses uniformly the bit index $i\in[h_{\mathrm{len}}]$, one of the three row
tests $p^t$, the grid residue $\alpha\in\frac1q[q]$, and a coordinate
$j_0\in[L]$ at which $x_{j_0}\ne (x_*)_{j_0}$, losing at most the polynomial
factor $3h_{\mathrm{len}}qL$; it aborts if the guessed $\alpha$ already lies
within $1/H$ of a rational of denominator at most $K$.

Partitioning $[0,1)^2$ into a $J\times J$ grid and placing the $J^2+1$ points
$(t\alpha\bmod 1,\,tH\alpha\bmod 1)$ for $t=0,\ldots,J^2$, two points must fall
in the same cell, and subtracting them yields an integer $1\le k'\le J^2=K$ such
that $\|k'\alpha\|_{\mathbb T}\le 1/J$ and $\|Hk'\alpha\|_{\mathbb T}\le 1/J$.
Let $\beta\in[-1/J,1/J]$ be the centered representative of $k'\alpha$, and let
$a$ be a nearest integer to $H\beta$. Then $|\beta|\le 1/J$,
$|H\beta-a|\le 1/J$, and $1\le |a|\le H$ (if $a=0$, then $\alpha$ would lie
within $1/(HJk')\le 1/H$ of a rational with denominator $k'\le K$, contradicting
the guess). For $w=[W(x)_j]_q/q$ and $e_j=\lfloor Hw\rfloor$, we have
$|\beta e_j-aw|\le|\beta|+|H\beta-a|\le 2/J$, so~\eqref{eq:pk-row-test} yields
\begin{equation}\label{eq:pk-approx}
\left\|\big((Vx)_j+aW(x)_j\big)/q\right\|_{\mathbb T}\le K\rho+2/J,
\end{equation}
where $V\in\mathbb Z_q^{d\times L}$ is the linear map sending the bit vector $x$
to $(k'p^t U_j)_{j=1}^d\bmod q$ (obtained by placing binary powers at the
commitment bit coordinates).

We show that~\eqref{eq:pk-approx} is impossible in an indistinguishable way of
sampling $F$ for this guess. Generating the entire sampler prefix preceding $F$
fixes $x_*$ and $W_*$, from which we set
\[
\sigma=1-2(x_*)_{j_0}\in\{\pm 1\},\qquad
b_0=(q/2)e_d-Vx_*-aW_*,\qquad
B=-V+\sigma b_0 e_{j_0}^t\in\mathbb Z_q^{d\times L}.
\]
We form an integer matrix $D_0$ by rounding entrywise integral representatives
of $B$ divided by the signed integer $a$, so that
\[
aD_0=B+D_1\pmod q,\qquad \|D_1\|_{\max}\le |a|/2 .
\]
No modular inverse of $a$ is needed. Drawing $F=F_0+D_0$ and setting
$v=W_*-Fx_*$ reproduces the exact original distribution when $F_0$ is uniform.
We then replace $F_0$ by a fresh small-projection matrix with $L$ columns and
hidden projection $t=(s_0,1)$ satisfying $\|t\|_1\le P^3$ and
$\|t^t F_0\bmod q\|_\infty\le E$; this transition is indistinguishable by
Lemma~\ref{lem:pk-lwe-basic}(1), and the reduction can check the guessed event
without knowing $t$. For any binary $x$ with $x_{j_0}\ne (x_*)_{j_0}$, we have
$\sigma(x-x_*)_{j_0}=1$, yielding the exact identity
\[
Vx+aW(x)=(q/2)e_d+D_1(x-x_*)+aF_0(x-x_*)\pmod q.
\]
Multiplying on the left by $t^t$ and dividing by $q$ puts
$t^t(Vx+aW(x))/q\bmod 1$ within $|a|L(P^3/2+E)/q\le 2P^{-80}$ of $1/2$. On the
other hand,~\eqref{eq:pk-approx} places the same quantity within
$P^3(K\rho+2/J)$ of $0$. Since $P^3(K\rho+2/J)+2P^{-80}\le 2P^{-57}+2P^{-1}+2P^{-80}<1/2$
for $P\ge 1024$, the guessed event has probability zero in the truncated
small-projection hybrid. Indistinguishability and the polynomial guessing factor
complete the proof.
\end{proof}

\subsection{Exact agreement of both branch decoders}

Suppose an accepted header with $x\ne x_*$ avoids the bad event of
Lemma~\ref{lem:pk-phases}. For each $i$ and $a\in\{0,1\}$, dividing the first two
row-test bounds by $g$ on $\mathbb R/\mathbb Z$ shows that $\phi_{ia}$ lies
within $1/(gH)$ of a point $r_a\in\mathcal D$. This $r_a$ is unique because
$2K^2<H$ implies $1/(gH)<\tfrac12\cdot 1/(gK^2)$. By the third row test,
$\phi_{i0}-\phi_{i1}$ lies within $1/H$ of some rational $z$ with denominator at
most $K$. Hence
\[
\|r_0-r_1-z\|_{\mathbb T}\le (1+2/g)/H < 1/(gK^3).
\]
Since the reduced denominator of $r_0-r_1-z$ divides $gb_0b_1b_2$ for integers
$1\le b_0,b_1,b_2\le K$, we must have $r_0-r_1-z=0\bmod 1$. Because $K$ is a
power of two and denominators of sums divide least common multiples, the
rationals modulo $1$ whose reduced denominator has power-of-two part at most $K$
form an additive subgroup of $\mathbb R/\mathbb Z$. As $z$ belongs to this
subgroup, $r_0$ and $r_1$ have identical membership, so the two branch decoders
output the \emph{exact same bit} at every position $i$.

\subsection{Excluding alternate responses on the designated input}

Now suppose an accepted header $h'=(C,U,R')$ has $x=x_*$ (so $C,U,e$ coincide
with $h_*$) and $R'\ne R$. Subtracting~\eqref{eq:pk-header-eq} for $R'$ and $R$
gives $M_i(R'_i-R_i)=0\pmod q$ for every $i$. If any nonlast entry of
$R'_i-R_i$ is nonzero in some half $a\in\{0,1\}$ and column $j$, the top $n$
rows of $A_{ia}$ annihilate that nonzero difference vector, whose entries lie in
$(-Z,Z)$. Guessing $(i,a)\in[h_{\mathrm{len}}]\times\{0,1\}$ uniformly, a
reduction to Lemma~\ref{lem:pk-lwe-basic}(3) places the challenge top matrix $T$
into $A_{ia}$, samples its bottom row with a fresh small secret, and executes
the full joint sampler (which needs no independent bottom row). Hence all
nonlast entries of $R'-R$ vanish except with negligible probability. The
remaining last-row difference satisfies $\Delta(R'_{i,\mathrm{last}}-R_{i,\mathrm{last}})=0\pmod q$,
forcing a multiple of $g$, which must be $0$ because both last rows lie in the
canonical range $[g]$.

Combining both cases, except with negligible probability, \emph{every header
$h\ne h_*$ recorded by an efficient procedure} either fails the public check or
decodes identically under all selectors $\theta$. In the consumed-input channel
game, the classical header is measured at each query interface, so the reduction
can record and scan the polynomial query transcript using both secrets without
extra disturbance.

\section{Pre-separation classical simulation}\label{sec:pk-pre-sim}

In the joint sampler of Section~\ref{sec:pk-header}, write $sk(k)$ for the
eventual opening to an independent Clifford key $k$, and let
$sk(\text{left})=(0,u_{i0})_i$ denote the vector of left-branch secrets.

First, before the challenge is issued, encountering the exact designated
header $h_*$ has negligible probability. In the real distribution we may
pre-sample the challenge header coins independently and keep them hidden until
challenge time. Whenever the top $n\times m$ submatrix of $A_{00}$ has full
binary rank (failure at most $2^{n-m}$), the top $n$ entries of the left half of
$C_0$ modulo $2$ are independent uniform bits conditional on $pk$, so a union
bound over $Q_p$ pre-challenge queries gives collision probability at most
$Q_p 2^{-n}+2^{n-m}$ plus the negligible exhaustion error. Since encountering
$h_*$ before the challenge is efficiently recognizable, Lemma~\ref{lem:pk-joint}
transfers this bound to the joint sampler with opened-key answers. We first
alter the experiment to reject $h_*$ prior to the challenge, and then replace
pre-separation decryptions on $h\ne h_*$ with decryptions under $sk(\text{left})$.
Coupling the measured headers and retained reference systems up to the first
discrepancy shows that, unless already charged for early contact, any
disagreement requires an accepted non-designated header on which the selectors
disagree---negligible by Section~\ref{sec:pk-consistency}. The resulting
pre-challenge stage is independent of $k$.

Between the challenge and separation, queries on $h_*$ still require a quantum
integrity argument (Section~\ref{sec:pk-clifford}). After separation, other
headers are always answered with the actual opened secret $sk(k)$.

\section{Clifford payload encoding and pre-separation integrity}\label{sec:pk-clifford}

Let $N=\ell+2n$. To encrypt $m\in\{0,1\}^\ell$, use the capped sampler below
for an $N$-qubit Clifford $D$ modulo global phase (idealized as uniform in
the proof at negligible statistical cost), represented by its signed Pauli
conjugation table $k\in\{0,1\}^{h_{\mathrm{len}}}$ ($h_{\mathrm{len}}=4N^2+2N$),
and sample an independent pad $r\leftarrow\{0,1\}^n$. The sender forms the
header $h$ encrypting $k$ (independently of $m$ and $r$) and outputs $(h,|\psi\rangle)$
where
\begin{equation}\label{eq:pk-payload}
|\psi\rangle = D|m,r,0^n\rangle .
\end{equation}
Ordinary decryption runs the public header check, decodes $k$ via $sk$, rejects
if $k$ is not a valid Clifford table, applies $D^\dagger$, and measures in the
computational basis; it outputs the first $\ell$ bits if the final $n$ bits are
$0^n$ and $\bot$ otherwise (discarding the pad $r$). Correctness follows from
Section~\ref{sec:pk-header}. On the protected header $h_*$, the tested channel
applies the same measurement while mapping the single basis outcome
$(m_b,r,0^n)$ to $\bot$, leaving all orthogonal valid payloads decrypted.

\subsection{Clifford representation and uniform sampling}

For $s$ qubits, index Hermitian Paulis $P_{a,b}=i^{a\cdot b}X^a Z^b$ by
$v=(a,b)\in\mathbb F_2^{2s}$. They satisfy
$P_v P_w=(-1)^{[v,w]}P_w P_v$ under the nondegenerate alternating form
$[(a,b),(c,d')]=a\cdot d'+b\cdot c\bmod 2$ and $\operatorname{Tr}(P_v P_w)=2^s\mathbf 1_{v=w}$.
A valid tableau specifies $2s$ signed Pauli images whose labels form a
symplectic basis in generator order ($4s^2+2s$ bits, verifiable by binary linear
algebra). Standard Gaussian elimination via single-qubit Hadamard/phase/Pauli
gates, swaps, and controlled-NOTs maps any valid first pair to $(Z_1,X_1)$ and
recurses on the remaining $s-1$ qubits, proving existence and polynomial-time
circuit synthesis for every valid tableau; uniqueness modulo global phase
follows from the Pauli matrix-basis property.

Uniform sampling chooses a uniform nonzero label in the remaining $2j$-dimensional
symplectic space, chooses a uniform partner with symplectic inner product $1$
(there are $2^{2j-1}$ partners), recurses on the $(2j-2)$-dimensional orthogonal
complement, and chooses the $2s$ signs independently. Capping zero rejections at
$n^2$ tries per step with a fixed valid fallback incurs negligible statistical
error. Left or right multiplication by any fixed Clifford preserves ideal uniformity,
and the action on nonzero Pauli labels is transitive.

\subsection{One-query Clifford integrity and chronological hybrid}

\begin{lemma}[One-query Clifford integrity]\label{lem:pk-integrity}
Fix $a\in\{0,1\}^N$ with valid tag $0^n$. Let $\mathcal E$ be any
trace-nonincreasing quantum operation independent of $D$ acting on $D|a\rangle$
(possibly retaining side registers). Averaged over uniform $D$, the probability
that applying $D^\dagger$ and measuring in the computational basis yields a
valid tag $0^n$ with outcome $a'\ne a$ is at most
\begin{equation}\label{eq:pk-eta}
\eta = \frac{(2^{N-n}-1)2^N}{4^N-1} \le 2^{-n}.
\end{equation}
\end{lemma}

\begin{proof}
Tracing out the side registers, we expand each Kraus operator of $\mathcal E$ as
$L_j=\sum_v c_{jv}P_v$, where $\sum_{j,v}|c_{jv}|^2\le 1$ from
$\sum_j L_j^\dagger L_j\preceq I$. Averaging $D$ over left multiplication by a
uniform Pauli cancels all cross terms $v\ne w$ in $D^\dagger L_j D$ by character
orthogonality. The identity term $v=0$ preserves $|a\rangle$ and never outputs
$a'\ne a$. By transitivity of the Clifford group on nonzero labels, each
$v\ne 0$ becomes uniform over all $4^N-1$ nonidentity Paulis up to sign. For
each of the $2^{N-n}-1$ other valid basis strings $a'\ne a$, exactly $2^N$
Pauli labels induce the bit flip $a\oplus a'$, giving~\eqref{eq:pk-eta}.
\end{proof}

We now apply Lemma~\ref{lem:pk-integrity} to the post-challenge, pre-separation
queries on $h_*$ in the hybrid of Section~\ref{sec:pk-pre-sim}, replacing them
by $\bot$ one query at a time in \emph{forward chronological order}. Once all earlier
$h_*$ queries have been replaced by $\bot$, every operation prior to the current
query (including left-secret answers on $h\ne h_*$) is independent of $D$
conditional on the sampler prefix, $(m_0,m_1)$, $b$, and $r$. Projecting onto
the $h_*$ branch defines a trace-nonincreasing map on $D|m_b,r,0^n\rangle$ with
independent ancilla, so Lemma~\ref{lem:pk-integrity} bounds the probability of
a message output by $\eta$. Moving the positive classical message blocks into
the $\bot$ block changes trace distance by at most $\eta$ while keeping the
classical description of $D$ intact for later release. Across $Q_m$
post-challenge pre-separation queries, the total cost is at most $Q_m\eta$.

\section{\texorpdfstring{T\kern.06em wo}{Two}-player bound with exact replay}\label{sec:pk-two-player}

This section is purely information-theoretic. Because the post-release tested
oracle remembers the challenger's private preparation coins, ordinary key
disclosure does not by itself render post-separation queries trivial.

\subsection{Reduction to a random Clifford basis and two classical lists}\label{sub:pk-bbc-reduction}

Fix distinct messages $m_0\ne m_1\in\{0,1\}^\ell$. As in the Clifford-subgroup
message-pair normalization of Bhattacharyya, Broadbent, and
Culf~\cite{bbc26}, a reversible affine permutation on $\{0,1\}^\ell$ maps
$(m_0,m_1)$ to $(0^\ell,10^{\ell-1})$ via bit flips, swaps, and
controlled-NOTs, and a coordinate permutation groups the single varying bit
together with the $n$-bit pad $r$ into an $s$-qubit variable register with
$s=n+1$ and $D_s=2^s$. Because such permutations are Clifford, right multiplication preserves uniformity
of $D$. We decompose the normalized Clifford into the product $D_0(I\otimes U)$,
drawing $D_0$ uniformly over the $N$-qubit Clifford group and $U$ independently
and uniformly on the $s$-qubit variable register, while the remaining $N-s$
fixed qubits remain $0$. Giving $D_0$ (and all sampler data independent of
$(U,x)$) even \emph{before} separation only strengthens the adversary, allowing
$D_0$ to be removed and reducing the challenge input to
\[
U|x\rangle,\qquad x=(b,r)\ \text{uniform in }\mathbb F_2^s .
\]
After separation, both players also learn $U$ and hence the full Clifford table
and actual secret key $sk(k)$. They implement ordinary decryption on $h\ne h_*$
locally. On $h_*$, knowing the basis $U$, each player simulates the consumed
tested channel by measuring locally in basis $U$, translating back via the known
coordinates, and querying a classical equality oracle for $x$ whenever the fixed
bits equal $0^{N-s}$ (valid even on retained purifications). Granting each
separated player $Q$ direct classical equality queries to $x$ therefore upper
bounds joint success.

\emph{Departure beyond}~\cite{bbc26}. Whereas~\cite{bbc26} analyzes two-player
unclonable encryption without post-disclosure replay oracles, here both
separated players retain adaptive equality access to the hidden $x=(b,r)$. For
each player, before the first positive equality answer, the algorithm executes
identically to its no-hit execution (all equality answers forced to $0$), which
produces a default guess bit and a list of at most $Q$ queried strings.
Awarding a player automatic success whenever $x$ appears in its no-hit list
dominates that player's local success effect pointwise for each $x$; since the
two players act on separate local Hilbert spaces, these operator inequalities
tensor and upper bound the joint winning probability even with arbitrary shared
entanglement.

Define
\[
D_s=2^s,\qquad h_0=\sqrt{2/D_s},\qquad
\varepsilon=(1+2Q)^2 h_0,\qquad
\zeta=4\sqrt Q\,(2/D_s)^{1/4},
\]
and for any $\delta>0$,
\[
\tau=\frac{\varepsilon(1+2/\delta)^2+\zeta/\delta}{\delta^2}.
\]
\begin{proposition}[Two-player replay bound]\label{prop:pk-replay}
For any splitting channel, local measurements, and size-$Q$ lists,
\begin{equation}\label{eq:pk-replay}
p_{\mathrm{joint}}\ \le\ \frac12+\frac{\delta+2(2+\delta)\tau}{4}.
\end{equation}
\end{proposition}
Setting $\delta=2^{-s/32}$ gives
$\varepsilon\delta^{-4}=\operatorname{poly}(Q)2^{-3s/8}$ and
$\zeta\delta^{-3}=\operatorname{poly}(Q)2^{-5s/32}$, so the excess above $1/2$
is exponentially small in $n$ for every polynomial $Q$.

\subsection{Score operators}

To decouple the splitting state from the random Clifford basis, we prepare a
maximally entangled state of local dimension $D_s$ across a reference $R$ and
the splitter's input, and measure $R$ in the conjugate basis
$R_{U,x}=\overline U|x\rangle\langle x|U^t$. Measuring $R$ first prepares
uniform $x$ and $U|x\rangle$ on the other half, and commutes with the splitter;
thus the state on $(R,B,C)$ prior to measurement is independent of $U$.

Dilate each player's no-hit POVM to a projective measurement on a fixed enlarged
local space (via Naimark extension $v\mapsto\sum_o\sqrt{M_o}v\otimes|o\rangle$
padded to a common local ancilla). Let $B_U,C_U$ be the local $\pm 1$ sign
observables of the default bits ($+1$ for output $0$), put
$\chi(x)=(-1)^{x_1}$, and let $F_{U,x}$ (resp.\ $G_{U,x}$) be Bob's (resp.\
Charlie's) projector onto the event that $x$ is in the no-hit list and the
default bit is wrong for $x$. For each fixed $U$, the $F_{U,x}$ commute with one
another and with $B_U$ and satisfy $\sum_x F_{U,x}\preceq QI$, and similarly for
$G_{U,x},C_U$. Suppressing identity tensor factors, define
\[
\begin{aligned}
L_U&=\sum_x R_{U,x}\big(\chi(x)B_U+2F_{U,x}\big),&
M_U&=\sum_x R_{U,x}\big(\chi(x)C_U+2G_{U,x}\big),\\
X&=\mathbb E_U L_U,\qquad Y=\mathbb E_U M_U,&
Z_1&=\mathbb E_U L_U M_U .
\end{aligned}
\]
Because $L_U,M_U$ are commuting Hermitian involutions equal to $+1$ on list-rule
success, the joint score is $p_{\mathrm{joint}}=\tfrac14\langle I+X+Y+Z_1\rangle$,
all three averaged operators are contractions, and pointwise on $\pm 1$ signs
\begin{equation}\label{eq:pk-diff-dom}
\pm(X-Y)\preceq I-Z_1 .
\end{equation}
Decompose $Z_1=Z_0+D_B+D_C+D_{BC}$, where
\[
\begin{aligned}
Z_0&=\mathbb E_U B_U C_U,&
D_B&=2\mathbb E_U\sum_x R_{U,x}\chi(x)F_{U,x}C_U,\\
D_C&=2\mathbb E_U\sum_x R_{U,x}\chi(x)B_U G_{U,x},&
D_{BC}&=4\mathbb E_U\sum_x R_{U,x}F_{U,x}G_{U,x}.
\end{aligned}
\]
Here $\|D_B\|,\|D_C\|\le 2$, and $Z_0+D_B$ is a contraction since it represents
the joint sign observable when only Bob uses the list correction.

\subsection{Mixed products and simultaneous list hits}\label{sub:pk-mixed}

We prove that for every integer $j\ge 0$, in operator norm,
\begin{equation}\label{eq:pk-mixed}
\|AZ_0^j B\|\le\varepsilon\quad (A\in\{X,D_B\},\ B\in\{Y,D_C\}),
\qquad \|D_{BC}\|\le\zeta .
\end{equation}

Write $T_{U,a}=\sum_x(-1)^{a\cdot x}R_{U,x}$ for $a\in\mathbb F_2^s$. These are
signed Hermitian Paulis whose labels form a maximal isotropic subspace
$\mathcal L_U\subset\mathbb F_2^{2s}$ of size $D_s$, with inverse relation
$R_{U,x}=D_s^{-1}\sum_a(-1)^{a\cdot x}T_{U,a}$. For independent uniform $U,V$,
set $I_{UV}=|\mathcal L_U\cap\mathcal L_V|$. Transitivity on nonzero Pauli labels
gives
\[
\mathbb E_{U,V}[I_{UV}]=1+\frac{(D_s-1)^2}{D_s^2-1}=\frac{2D_s}{D_s+1}<2,
\]
and Pauli orthogonality gives $\operatorname{Tr}(R_{U,x}R_{V,y})\le I_{UV}/D_s$.
Let $S_{UV}$ be the $D_s\times D_s$ matrix of commutation signs
$(-1)^{[u,v]}$ between $\mathcal L_U$ and $\mathcal L_V$. Two rows $u,u'$ have
dot product $0$ unless $u\oplus u'\in\mathcal L_V^\perp=\mathcal L_V$, in which
case their dot product is $D_s$; hence the row Gram matrix consists of
all-$D_s$ blocks of size $I_{UV}$, so $\|S_{UV}/D_s\|=\sqrt{I_{UV}/D_s}$.
Similarly, the commutation-sign matrix between $\mathcal L_U$ and all nonzero
labels, scaled by $1/\sqrt{D_s(D_s^2-1)}$, has norm at most
$\sqrt{D_s/(D_s^2-1)}\le h_0$ (obtained by deleting the zero-label column from
an orthogonal-row matrix of squared row norm $D_s^2$), and between all nonzero
labels and all nonzero labels has normalized norm at most
$D_s/(D_s^2-1)\le h_0$.

To lift scalar sign bounds to operators, observe that for probability weights
$(p_i),(q_{j'})$, scalar signs $\sigma_{ij'}$, and contractions $H_i,K_{j'}$ on a
Hilbert space, the weighted scalar matrix $S=(\sqrt{p_i q_{j'}}\sigma_{ij'})_{i,j'}$ gives
\begin{equation}\label{eq:pk-block-factor}
\left\|\sum_{i,j'}p_i q_{j'} \sigma_{ij'} K_{j'} H_i\right\|\le \|S\|.
\end{equation}
Indeed, the operator factors as the block row $(\sqrt{q_{j'}}K_{j'})_{j'}$ times
$(S^{\mathsf{T}}\otimes I)$ times the block column $(\sqrt{p_i}H_i)_i^{\rm col}$.
Both outer maps are contractions; transposing only the scalar matrix preserves
its operator norm. Duplicate labels can be grouped isometrically using
square-root weights.

Now $Z_0^j$ is an average of products $I_R\otimes B'\otimes C'$ of local
contractions $B',C'$ (products of $j$ local observables). Fix one such $(B',C')$.
Expand $X$ into its default term $\mathbb E_U T_{U,e_1}B_U$ and its list term
$2\mathbb E_{U,a}T_{U,a}\sum_x(-1)^{a\cdot x}F_{U,x}$, where the local Fourier
coefficient has norm at most $Q$ because $\sum_x F_{U,x}\preceq QI$. The
expansion of $D_B$ has only the list term (with $\chi(x)$ inside the sum and an
extra factor $C_U$); expand $Y,D_C$ symmetrically on the right.

In each cross term of $A(I_R\otimes B'\otimes C')B$, condition first on the
basis $U$ (resp.\ $V$) of any list factor while keeping the full basis average
for any default factor (whose label is uniform over all nonzero labels). Move any
extra $C_U$ from $D_B$ to the far left and any extra $B_V$ from $D_C$ to the far
right (they commute with every other factor in their own term and are fixed
contractions for the conditioned bases). Absorb $B'$ on the right of the left
local Bob coefficient and $C'$ on the left of the right local Charlie
coefficient. What remains in each summand is a product of (reference Pauli
$\otimes$ Bob contraction) followed by (reference Pauli $\otimes$ Charlie
contraction). Commuting these two factors swaps only operators on distinct player
systems and introduces the exact scalar Pauli commutation sign on $R$. Applying
\eqref{eq:pk-block-factor}, averaging $\sqrt{I_{UV}/D_s}$ over independent
$(U,V)$ via Jensen's inequality ($\mathbb E\sqrt{I_{UV}/D_s}\le\sqrt{\mathbb E I_{UV}/D_s}<h_0$),
and summing weights at most $1+2Q$ on each side yields $\|AZ_0^j B\|\le\varepsilon$
uniformly in $j\ge 0$.

For $D_{BC}$, set $P_U=\sum_x R_{U,x}F_{U,x}G_{U,x}$, which is a projection
dominated by $A_U=\sum_x R_{U,x}F_{U,x}$ and $B'_U=\sum_x R_{U,x}G_{U,x}$.
Diagonalizing Bob's $U$-measurement and Charlie's $V$-measurement on their
separate spaces decomposes $A_U B'_V$ into blocks where each block is a product
of two reference subspace projections of rank at most $Q$ in bases $U$ and $V$;
the Hilbert--Schmidt norm of their overlap matrix bounds each block norm by
$Q\sqrt{I_{UV}/D_s}$. Thus
\[
\|\mathbb E_U P_U\|^2 = \|\mathbb E_{U,V} P_U P_V\|
\le \mathbb E_{U,V}\|A_U B'_V\| \le Q\sqrt{2/D_s},
\]
and multiplying the square root by $4$ gives $\|D_{BC}\|\le\zeta$.

\subsection{Resolvent argument and the \texorpdfstring{$1/2$}{1/2} threshold}

Define the three positive resolvents
\[
R_0=((1+\delta)I-Z_0)^{-1},\qquad
R_B=((1+\delta)I-(Z_0+D_B))^{-1},\qquad
R=((1+\delta)I-Z_1)^{-1},
\]
each of operator norm at most $1/\delta$. Expanding
$R_0=(1+\delta)^{-1}\sum_{j\ge 0}(1+\delta)^{-j}Z_0^j$ and
applying~\eqref{eq:pk-mixed} gives $\|A R_0 B\|\le\varepsilon/\delta$ for all
four pairs $(A,B)$. The exact ordered resolvent identities
\[
R_B=R_0+R_B D_B R_0,\qquad R=R_B+R_B(D_C+D_{BC})R
\]
then yield $\|X R_B B\|\le(1+2/\delta)\varepsilon/\delta$ for $B\in\{Y,D_C\}$
and hence
\[
\|XRY\|\le (1+2/\delta)^2\frac{\varepsilon}{\delta}+\frac{\zeta}{\delta^2}.
\]
Setting $A'=R^{1/2}XR^{1/2}$ and $B'=R^{1/2}YR^{1/2}$ gives
$\|A'B'\|\le\tau$, while~\eqref{eq:pk-diff-dom} implies
$\pm(A'-B')\preceq R^{1/2}((1+\delta)I-Z_1)R^{1/2}=I$, so $\|A'-B'\|\le 1$. By
the noncommutative identity $(A'+B')^2=(A'-B')^2+2(A'B'+B'A')$, we obtain
$\|A'+B'\|\le\sqrt{1+4\tau}\le 1+2\tau$. Undoing the congruence yields
\[
X+Y+Z_1\preceq (1+\delta)I+2\tau((1+\delta)I-Z_1)
\preceq \big(1+\delta+2(2+\delta)\tau\big)I,
\]
and substituting into $p_{\mathrm{joint}}=\tfrac14\langle I+X+Y+Z_1\rangle$
proves Proposition~\ref{prop:pk-replay}. (If $m_0=m_1$, then $b$ is independent
of the entire game and $p_{\mathrm{joint}}\le 1/2$ directly.)

\section{Composition for the consumed-input channel}\label{sec:pk-composition}

Combining Sections~\ref{sec:pk-lwe}--\ref{sec:pk-two-player} in a single common
winning-event hybrid sequence proves Theorem~\ref{thm:pk-main} for the
consumed-input decryption channel:
\begin{enumerate}
\item In the real experiment, pre-sample the independent Clifford table $k$,
designated header $h_*$, and pad $r$ in advance (keeping them hidden until the
challenge is requested) and prepare the payload~\eqref{eq:pk-payload} only after
$(m_0,m_1)$ is chosen. This is distributionally identical to the real game.
\item We switch $(pk,h_*,sk)$ to the joint sampler of Section~\ref{sec:pk-header}
opened to $k$. By Lemma~\ref{lem:pk-joint}, the entire efficient game (including
queries, separation, key release, and the joint score) distinguishes this step
with negligible advantage; no reduction ever discloses a secret for a matrix
whose distribution is switched.
\item By Section~\ref{sec:pk-pre-sim}, we first reject $h_*$ before the challenge,
then answer all pre-separation queries on $h\ne h_*$ with $sk(\text{left})$, at
negligible trace-distance cost, while retaining the true opening $sk(k)$ for
post-separation disclosure and post-separation queries.
\item Applying Lemma~\ref{lem:pk-integrity} chronologically replaces all $Q_m$
post-challenge, pre-separation queries on $h_*$ by $\bot$, at cost at most
$Q_m\eta\le Q_m 2^{-n}$. Post-separation oracles remain untouched.
\item After steps~1--4 the pre-separation oracle \emph{rule}, exogenous
sampler data and pre-challenge workspace (including the chosen pair) are
independent of $(k,r)$. Fixing those data gives a single $(k,r)$-independent
quantum instrument $\{\Phi_t\}_t$ whose only $(k,r)$-dependent input is the
challenge state. Its output, with subnormalized branches, is
\[
\sum_t |t\rangle\langle t|\otimes
\Phi_t\big(D|m_b,r,0^n\rangle\langle m_b,r,0^n|D^\dagger\big).
\]
The record $t$ may depend on $(k,r)$. Keep it in the splitting channel's
output registers in the EPR argument, without conditioning on its value.
Giving both separated recipients the sampler coins and full Clifford table
lets them compute $sk(k)$ and decrypt $h\ne h_*$ locally; $Q$ classical
equality queries to $x=(b,r)$ simulate replay on $h_*$. Thus
Proposition~\ref{prop:pk-replay} applies without further loss, giving
\[
\Pr[\widehat b_B=\widehat b_C=b]
\le \frac12+\frac{\delta+2(2+\delta)\tau}{4}+Q_m 2^{-n}+\operatorname{negl}(n).
\]
\end{enumerate}
None of the polynomial analysis bounds limits how many ordinary public
encryptions $pk$ supports, and ordinary public encryptions require no secret in
any hybrid. Before disclosure, averaging the uniform Clifford makes the
challenge input maximally mixed for either bit. By linearity the same channel,
including its classical record, has identical averaged outputs. Reversing
steps~1--4 gives ordinary single-receiver indistinguishability.

\section{Coherent reversible decryption}\label{sec:pk-coherent}

We now prove Theorem~\ref{thm:pk-main} for a fully coherent unitary decryption
interface, removing the classical-header measurement assumption of
Sections~\ref{sec:pk-statement}--\ref{sec:pk-composition}.

\subsection{Exact unitary interface}

For each classical header $h$, ordinary decryption defines an orthogonal
projective resolution $\{\Pi_{h,a}\}_{a\in\{0,1\}^\ell\cup\{\bot\}}$ on the
payload space (setting $\Pi_{h,\bot}=I$ whenever $h$ fails the public check or
decodes an invalid Clifford table, and otherwise grouping computational-basis
outcomes after applying $D^\dagger$). On a valid challenge the tested measurement at $h_*$
uses the same projections except that the challenge ray $|\psi_*\rangle\langle\psi_*|$
is reassigned from $m_b$ to $\bot$. An exhausted header already rejects the
whole block; charge its probability without conditioning on success. Define
the reversible decryption unitary by linearly extending
\begin{equation}\label{eq:pk-unitary}
|h\rangle|\xi\rangle|z\rangle\ \longmapsto\
\sum_{a\in\{0,1\}^\ell\cup\{\bot\}}
|h\rangle\Pi_{h,a}|\xi\rangle|z\oplus\operatorname{code}(a)\rangle,
\end{equation}
where $\operatorname{code}(\bot)=0^{\ell+1}$ and $\operatorname{code}(m)=1\|m$.
This operator is a self-inverse unitary with no unspecified phases or garbage,
implemented coherently by controlled classical header decoding, basis rotation,
answer XOR, and uncomputation; the consumed-input channel is recovered by
initializing $|z\rangle=|0^{\ell+1}\rangle$, measuring the answer register, and
discarding the query registers. Controlled calls are permitted and counted as
queries.

\emph{Terminology note.} We describe~\eqref{eq:pk-unitary} as
\emph{ciphertext-register-preserving} in the exact operational sense that the
unitary retains the ciphertext register and preserves each individual decryption
eigenspace $|h\rangle\Pi_{h,a}$; when queried on a superposition of states with
different decryption outcomes and the answer register is subsequently discarded,
entanglement with the answer register naturally dephases across outcomes and
need not leave the reduced density matrix of an arbitrary superposition
invariant.

\subsection{Pre-separation coherent hybrids}

The transition from the real game to the joint sampler still holds because the
reduction implements~\eqref{eq:pk-unitary} locally. For subsequent oracle
substitutions, if two unitaries agree outside an input projection $P_0$, their
action on any unit vector $\xi$ (with arbitrary reference) differs in norm by at
most $2\|P_0\xi\|$, bounding trace distance by $2\sqrt{p}$ when $P_0$ has mean
weight $p$. Over $Q'$ query slots with average hybrid weight $\bar p$, the total
trace-distance cost is at most $2Q'\sqrt{\bar p}$, and an efficient reduction
estimates $\bar p$ without observing a coherent transcript by choosing a uniform
slot, running the hybrid prefix, and measuring only the input header at that
slot.
\begin{enumerate}
\item Pre-challenge calls on $h_*$ are replaced by rejection in \emph{reverse}
chronological order. Each prefix uses only the original opened key without any
replay test, so the expected $h_*$ weight at a uniform slot is negligible by the
binary-rank argument of Section~\ref{sec:pk-pre-sim} and Lemma~\ref{lem:pk-joint}.
\item All pre-separation calls on $h\ne h_*$ are then replaced by the
left-secret unitary. The two unitaries agree outside the exceptional-header
event of Section~\ref{sec:pk-consistency}; a single header measurement at a
uniform hybrid slot contradicts Section~\ref{sec:pk-consistency} if the mean
weight is non-negligible.
\item Finally, the $Q_m$ post-challenge, pre-separation calls on $h_*$ are
replaced by rejection in \emph{forward} chronological order. At each slot the
modified prefix is independent of $D$ except for the challenge state, and the
two unitaries agree outside the projection onto $h_*$ paired with a valid basis
outcome different from the challenge. By Lemma~\ref{lem:pk-integrity} (which
bounds the input projection weight regardless of how outputs are returned), the
mean weight is at most $\eta$, contributing total trace distance at most
$2Q_m\sqrt{\eta}$.
\end{enumerate}

\subsection{Post-separation coherent equality reduction and operator bounds}

After separation, each player makes at most $Q$ calls to~\eqref{eq:pk-unitary}.
Knowing $sk(k)$ and the Clifford basis $U$, a player implements the ordinary
unitary locally. On $h_*$, correcting the XOR answer on the single challenge ray
requires testing whether the fixed register equals $0^{N-s}$ and the variable
register equals $x$, computing the ordinary message from the query's own basis
label, undoing its XOR into the answer register, and uncomputing the equality
flag. Computing and erasing this equality flag uses at most two calls per
decryption query to the coherent equality oracle
\[
|y,c\rangle\longmapsto |y,c\oplus [y=x]\rangle,
\]
so each player receives $q_e=2Q$ coherent equality queries.

Fix $U$ and purify each player's circuit (padding and controlling queries as
needed), taking the all-identity equality oracle as the default circuit. Let
$B_{U,x}$ be Bob's Hermitian sign involution obtained by running his real
circuit, applying the output-bit sign, and uncomputing the circuit, and let $B_U$
be its all-identity version; define $C_{U,x},C_U$ analogously. We write
\[
F_x=B_{U,x}-B_U,\qquad G_x=C_{U,x}-C_U,\qquad L_e=4q_e=8Q
\]
(suppressing $U$). Each difference has norm at most $2$, and the full sign
circuit uses at most $2q_e$ equality queries. Telescoping $(B_{U,x}-B_U)v$ over
the $2q_e$ queries with identity prefixes and real suffixes gives a sum of
vectors of lengths at most twice the address-$x$ component norms of the
identity-prefix states; applying Cauchy--Schwarz across the $2q_e$ slots and
summing over $x\in\mathbb F_2^s$ yields the operator inequalities
\begin{equation}\label{eq:pk-coh-sq}
\sum_x F_x^2\preceq L_e^2 I,\qquad \sum_x G_x^2\preceq L_e^2 I .
\end{equation}

In the EPR representation of Section~\ref{sec:pk-two-player}, set
\[
L_U=\sum_x R_{U,x}\chi(x)(B_U+F_x),\qquad
M_U=\sum_x R_{U,x}\chi(x)(C_U+G_x),
\]
which remain commuting Hermitian involutions, leaving~\eqref{eq:pk-diff-dom} and
$p_{\mathrm{joint}}=\tfrac14\langle I+X+Y+Z_1\rangle$ intact with the same $Z_0$
and
\[
D_B=\mathbb E_U\sum_x R_{U,x}F_x C_U,\qquad
D_C=\mathbb E_U\sum_x R_{U,x}B_U G_x,\qquad
D_{BC}=\mathbb E_U\sum_x R_{U,x}F_x G_x .
\]
Again $\|D_B\|,\|D_C\|\le 2$ and $Z_0+D_B$ is a contraction. We show that the
estimates~\eqref{eq:pk-mixed} hold with
\begin{equation}\label{eq:pk-coh-eps}
\varepsilon_c=(1+L_e)^2\sqrt{2/D_s},\qquad
\zeta_c=2L_e(2/D_s)^{1/4}.
\end{equation}

For the mixed products, let $\widehat F_a=\sum_x(-1)^{a\cdot x}\omega_x F_x$
with $\omega_x\in\{1,\chi(x)\}$. Even though distinct $F_x$ need not commute,
character orthogonality cancels cross terms without changing multiplication
order, yielding
\[
D_s^{-1}\sum_a \widehat F_a^2 = \sum_x F_x^2 \preceq L_e^2 I,
\]
and analogously for $G$. In the block factorization~\eqref{eq:pk-block-factor},
only the operator norms of the full block column
$(\|\sum_i p_i H_i^\dagger H_i\|)^{1/2}$ and full block row
$(\|\sum_{j'} q_{j'} K_{j'}K_{j'}^\dagger\|)^{1/2}$ enter. With left local
coefficients $\widehat F_a B'$ (for a fixed intervening contraction $B'$) and
right local coefficients $C'\widehat G_a$, these block norms are at most $L_e$,
while default terms have norm at most $1$. Reversing the Pauli factors across
distinct player spaces and applying the identical scalar sign bounds from
Section~\ref{sub:pk-mixed} proves $\|AZ_0^j B\|\le\varepsilon_c$.

For the double correction, write $N_U=\sum_x R_{U,x}F_{U,x}G_{U,x}$. For
independent $U,V$, view $N_U N_V$ as a block matrix from the $V$-basis to the
$U$-basis of $R$. Factor out the left block diagonal $\operatorname{diag}(G_{U,x})$
and right block diagonal $\operatorname{diag}(F_{V,y})$ (each of norm at most
$2$); the middle $(x,y)$ block is $c_{xy}F_{U,x}G_{V,y}$ with
$c_{xy}=\langle\overline U x\mid\overline V y\rangle$ satisfying
$|c_{xy}|\le\sqrt{I_{UV}/D_s}$. Pair the image of a unit input $(w_y)$ with
a unit output test vector $(v_x)$, taking inner products linear in the second
argument. Since $F_{U,x}G_{V,y}=G_{V,y}F_{U,x}$ on separate player spaces
and $G_{V,y}^\dagger=G_{V,y}$, Cauchy--Schwarz and~\eqref{eq:pk-coh-sq} give
\[
\begin{aligned}
\left|\sum_{x,y}c_{xy}\langle v_x,F_{U,x}G_{V,y}w_y\rangle\right|
&=\left|\sum_{x,y}c_{xy}\langle G_{V,y}v_x,F_{U,x}w_y\rangle\right|\\
&\le \sqrt{I_{UV}/D_s}\sum_{x,y}\|G_{V,y}v_x\|\,\|F_{U,x}w_y\|\\
&\le \sqrt{I_{UV}/D_s}\,L_e^2 .
\end{aligned}
\]
Hence $\|\mathbb E_U N_U\|^2\le\mathbb E_{U,V}\|N_U N_V\|\le 4L_e^2\sqrt{2/D_s}$,
giving $\|D_{BC}\|\le\zeta_c$. Substituting~\eqref{eq:pk-coh-eps} into the
resolvent proof of Section~\ref{sec:pk-two-player} proves
Proposition~\ref{prop:pk-replay} with $(\varepsilon_c,\zeta_c)$, completing the
proof of Theorem~\ref{thm:pk-main} for the coherent unitary
interface~\eqref{eq:pk-unitary}.

\section{Explicit Part~II reduction accounting}\label{sec:pk-accounting}

Fix a QPT strategy with pre-challenge query bound $Q_p$, post-challenge
pre-separation bound $Q_m$, and per-player post-separation bound $Q$. Under
ideal uniform finite sampling and truncated discrete Gaussian errors, let
$a_{\mathrm{proj}}$ bound the small-projection versus uniform distinguishing
advantages used by our reductions (using $2n$ extra columns, rank-failure loss
at most $2^{-n}$, plus Gaussian truncation), and let $a_{\mathrm{row}}$ bound
the plain bottom-row comparison of Lemma~\ref{lem:pk-lwe-basic}(3) on $m$
columns. In a sequence of $h_{\mathrm{len}}$ branch flips, picking a uniform
index avoids nonuniform hybrid choices. Charge only the first discrepancy:
early contact in the opened-key prefix, then other headers, then integrity
on $h_*$. For alternate responses, guess one of $2h_{\mathrm{len}}$ halves
and validate the relation before the row test. Conditional on validation,
the uniform hit bound $(2mEZ+Z)/q$ plus the error tail is below $1/2$,
so the gap exceeds $1/2$ and the loss is at most $4h_{\mathrm{len}}$. Define
\[
\begin{aligned}
b_{\mathrm{cap}}&=(4P^{-3})^n,\\
b_{\mathrm{tup}}&=b_{\mathrm{cap}}+\frac{\sqrt{2^{-n}+2^{n-m}}}{2\mu}
                  +h_{\mathrm{len}}(2a_{\mathrm{proj}}+2^{-2n}),\\
b_{\mathrm{early}}&=b_{\mathrm{tup}}+b_{\mathrm{cap}}+2^{n-m}+Q_p 2^{-n},\\
b_{\mathrm{other}}&=3h_{\mathrm{len}}qL\,a_{\mathrm{proj}}+4h_{\mathrm{len}}a_{\mathrm{row}},
\end{aligned}
\]
each capped at $1$. Let $S(\varepsilon,\zeta)$ denote the right-hand side
of~\eqref{eq:pk-replay} at $s=n+1$ and $\delta=2^{-s/32}$. Then the final joint
winning probability satisfies
\[
p_{\mathrm{joint}}\le S(\varepsilon,\zeta)+b_{\mathrm{tup}}+b_{\mathrm{early}}
+b_{\mathrm{other}}+Q_m\eta
\]
for the consumed-input channel, and
\[
p_{\mathrm{joint}}\le S(\varepsilon_c,\zeta_c)+b_{\mathrm{tup}}
+2Q_p\sqrt{b_{\mathrm{early}}}
+2(Q_p+Q_m)\sqrt{b_{\mathrm{other}}}
+2Q_m\sqrt{\eta}
\]
for the coherent unitary~\eqref{eq:pk-unitary}, plus negligible finite-precision
and rejection-cap sampling errors. Note that the polynomial modulus $q$ enters
both in parameter efficiency and in the polynomial residue-guessing factor
$3h_{\mathrm{len}}qL$; the large exponents in Section~\ref{sec:pk-lwe} separate
error scales asymptotically rather than targeting concrete efficiency.

\section{Receiver-opening capacity and scope of a single challenge}\label{sec:pk-obstruction}

Theorem~\ref{thm:pk-main} supports any polynomial number of ordinary public
encryptions alongside one protected challenge. We conclude Part~II by proving
unconditional capacity bounds that separate the \emph{independent receiver-opening
proof method} from unrestricted multi-challenge extensions, without asserting an
impossibility theorem for multi-challenge unclonable encryption in general.

\subsection{Sharp finite counting bound}

Let $T$ be a classical prefix containing the public key, designated classical
headers, and all classical data available to the receiver decoder prior to final
opening, and let $K$ be a finite target string or tuple (for example, $Q_c$
independent one-time keys to be recovered from $Q_c$ designated headers). At
opening time, an arbitrary (even unbounded) simulator knowing $(T,K)$ sends a
single common classical opening string $S$ from an alphabet of size $M$ to a
fixed receiver rule (which may use fresh coins, quantum computation, and
consistency checks against prior oracle answers, but receives no other
$K$-dependent input). For each $t$, let $p_{(1)}(t)\ge p_{(2)}(t)\ge\cdots$
list the conditional probabilities $\Pr[K=k\mid T=t]$ in nonincreasing order,
padded with zeros.

\begin{proposition}[Top-mass opening bound]\label{prop:pk-capacity}
For every joint classical distribution $(T,K)$ and every opening alphabet of
size $M$,
\begin{equation}\label{eq:pk-cap-a}
\Pr[\text{all openings correct and consistent}]
\ \le\ \mathbb E_T\sum_{j=1}^{M} p_{(j)}(T).
\end{equation}
\end{proposition}

\begin{proof}
For each fixed $t$ and opening string $s$, let $d_{t,s}(k)$ be the probability
that the receiver rule outputs $k$ on $(t,s)$ (ignoring consistency tests only
increases success). Then $\sum_k d_{t,s}(k)\le 1$, so the weights
$w_k=\max_s d_{t,s}(k)$ satisfy $0\le w_k\le 1$ and $\sum_k w_k\le M$. The
linear functional $\sum_k \Pr[K=k\mid T=t]\,w_k$ is maximized by placing weight
$1$ on the $M$ largest conditional probabilities. Averaging over $t$
yields~\eqref{eq:pk-cap-a}. Equality is achievable as a coding-capacity
statement by assigning the $M$ strings to the top $M$ targets at each $t$ with
vacuous consistency checks.
\end{proof}

\emph{Uniform independent targets.} Suppose $K=(K_1,\ldots,K_{Q_c})$ consists of
independent uniform bit strings of lengths $l_1,\ldots,l_{Q_c}$ with total
length $L_*=\sum_{i=1}^{Q_c} l_i$, and suppose $K$ is \emph{statistically
independent of the decoder's entire prior information $T$} (including $pk$, all
designated headers, and any classical pre-opening transcript). For a
fixed-length $s$-bit classical opening ($M=2^s$), Proposition~\ref{prop:pk-capacity} gives
\begin{equation}\label{eq:pk-cap-b}
p_{\mathrm{open}}\le\min(1,2^{s-L_*}),\qquad
s\ge\lceil L_*+\log_2(1-\epsilon-\nu)\rceil
\end{equation}
whenever simulated recovery must succeed with probability at least
$1-\epsilon-\nu>0$ (for instance, from real error $\epsilon$ and real/simulated
gap $\nu$ on an efficient joint recovery test). For distinguishable lengths
$0$ through $s$, replace~\eqref{eq:pk-cap-b} by
$p_{\mathrm{open}}\le\min(1,(2^{s+1}-1)2^{-L_*})$, since there are
$2^{s+1}-1$ strings. Thus any fixed polynomial
opening length $s(n)$ cannot serve every polynomial $Q_c(n)$ in the
independent-opening method class, whereas ordinary encryptions do not enter
$L_*$.

More generally, when $T$ may correlate with $K$, define the conditional
min-entropy quantity $2^{-h}=\mathbb E_T\max_k\Pr[K=k\mid T]$. The exact
top-$M$ sum~\eqref{eq:pk-cap-a} is at most $M2^{-h}$ and hence at most
$\min(1,M2^{-h})$. The uncapped gap is
$\mathbb E_T\sum_{j=1}^M(p_{(1)}(T)-p_{(j)}(T))$. It is positive exactly
when the top $M$ conditional masses are not all equal on a set of positive
probability. Strictness persists if the cap at one does not bind. For constant
$T$, masses $(2/5,2/5,1/5)$ and $M=2$ give equality at $4/5$. If
$(T,K)$ is within total variation distance $\gamma$ of an independent uniform
$L_*$-bit law, the bound becomes $\min(1,M2^{-L_*}+\gamma)$; purely
computational hiding does not imply this statistical hypothesis.

\subsection{Exact Clifford target entropy and complementary-pair restriction}

A uniform signed $N$-qubit Clifford tableau does \emph{not} have uniform entropy
$4N^2+2N$; its exact cardinality is
\[
A_N = 2^{2N}\prod_{j=1}^{N}\big((4^j-1)\,2^{2j-1}\big),
\qquad
\log_2 A_N = 2N^2+3N+\sum_{j=1}^{N}\log_2(1-4^{-j}).
\]
For $Q_c$ independent uniform Clifford targets independent of $T$,
Proposition~\ref{prop:pk-capacity} gives $p_{\mathrm{open}}\le\min(1,2^s/A_N^{Q_c})$.
Moreover, for direct repetition of the complementary-pair headers of
Section~\ref{sec:pk-header} with a single shared selector vector $\theta$, once
the predetermined branch readings of all $Q_c$ headers are fixed by $T$, the
first target determines $\theta$ bijectively and every subsequent target is
forced to be the first XOR a fixed mask; hence at most $A_N$ of the $A_N^{Q_c}$
tuples are attainable, yielding $p_{\mathrm{open}}\le A_N^{1-Q_c}$.

\subsection{Quantum openings, repeated-bit games, and oracle boundaries}

Replacing a classical opening by an unshared $s$-qubit quantum register
($M=2^s$) leaves~\eqref{eq:pk-cap-a} unchanged for joint recovery of $K$ under a
fixed independent prefix $T$: for any decoding POVM $\{E_k\}$ and opening states
$\rho_k\preceq I$, $\operatorname{Tr}(E_k\rho_k)\le\min(1,\operatorname{Tr} E_k)$
and $\sum_k\operatorname{Tr} E_k\le M$. Allowing prior target-independent
entanglement replaces $M$ by $M^2$: for each fixed prefix the decoder's
prior register must have the same marginal $\sigma$ for every target, i.e.,
$\operatorname{Tr}_{\rm opening}\rho_k=\sigma$. Block positivity and
Cauchy--Schwarz give $\rho_k\preceq M\,I\otimes\sigma$, hence the $M^2$
budget, attainable by superdense coding. For classical openings each
subnormalized steered state is bounded by $\sigma$, so each string contributes
at most one to the budget, still $M$ in total. Thus quantum openings still
require linear growth in $L_*$ for joint independent-target recovery.

Finally, we highlight three distinct boundaries:
\begin{itemize}
\item \emph{Multiple challenges.} Supplying two separate, individually
decryptable challenges encrypting the \emph{same} hidden bit $b$ to only two
separated recipients immediately allows joint success at least
$1-\epsilon_1-\epsilon_2$ by routing one untouched ciphertext to each recipient;
this is a specification incompatibility for $2$ receivers and does not preclude
independent-bit vector games, random-index games (as in Part~I), or
$(q+1)$-receiver games for $q$ ciphertexts.
\item \emph{Pre-separation discrepancy.} Whenever two possible openings yield
distinct deterministic classical answers on a non-designated accepted header,
any single branch-independent simulator incurs distance at least $1/2$ on one of
them; Section~\ref{sec:pk-consistency} resolves this via computational header
consistency.
\item \emph{Post-separation padding.} Assume distinct messages, a valid header,
exact decoding and the exact basis-replay oracle. Then
without hidden padding ($R=1$) a receiver knowing $sk$ could prepare the basis
state of $m_0$ and test whether the oracle rejects, distinguishing $b=0$ from
$b=1$ with certainty. With a uniform pad of size $R$, let both players test
the same $Q\le R$ distinct pads for $m_0$ and guess zero on any rejection,
one otherwise. Joint success is $(1+Q/R)/2$, not a universal upper bound.
Part~II sets $R=2^n$ and controls
arbitrary entangled quantum strategies via Proposition~\ref{prop:pk-replay} and
Section~\ref{sec:pk-coherent}.
\end{itemize}

\section{Prior work and finite verification}\label{sec:context}

\subsection*{Foundational unclonable encryption and CPA-level public-key upgrades}

Broadbent and Lord~\cite{bl} formalized unclonable encryption and analyzed
conjugate coding with an oracle-modeled quantum-secure pseudorandom function.
Ananth and Kaleoglu~\cite{ak21} developed fake-key techniques for private- and
public-key schemes, with reuse for distinguishing security and a single
ciphertext in the cloning game. Ananth, Kaleoglu, Li, Liu,
and Zhandry~\cite{akllz22} established unclonable indistinguishability in the
quantum random oracle model (QROM); see Majenz, Schaffner, and Tahmasbi~\cite{mst21}
for structural limits and limitations of simultaneous one-way-to-hiding, and Ananth,
Kaleoglu, and Liu~\cite{akl23} for general cloning games. In the standard model,
Hiroka, Kitagawa, Nishimaki, and Yamakawa~\cite[Appendix~E, Lemma~E.2]{hkny23}
showed that combining one-time unclonable secret-key encryption with
receiver-noncommitting encryption with quantum ciphertexts gives public-key
unclonable IND-CPA. Part~II goes beyond that CPA composition by resolving two
additional obligations simultaneously under Plain LWE: computational consistency
of all malformed non-designated headers before separation
(Section~\ref{sec:pk-consistency}) and exact replay-dependent two-player
security both before and after secret-key disclosure
(Sections~\ref{sec:pk-clifford}--\ref{sec:pk-coherent}).

\subsection*{Single-decryptor encryption, multi-copy security, and 2026--2027 advances}

Kitagawa and Nishimaki~\cite{kn} construct one-time secret-key single-decryptor
encryption (SDE) from LWE and obtain one-out-of-many unclonable encryption.
Behera, \c{C}akan, and Goyal~\cite{bcg} prove correlated-challenge security for
the Kitagawa--Yamakawa SDE scheme from indistinguishability obfuscation (iO)
and one-way functions. Kitagawa, Nishimaki, Shirakawa, and Yamakawa~\cite{knsy}
obtain robust SDE via copy-protected trapdoor functions from iO and LWE.
\c{C}akan, Goyal, Kitagawa, Nishimaki, and Yamakawa~\cite{cgkny26} obtain
multi-copy indistinguishability in the QROM and plain-model search security
from LWE for bounded copies or iO and one-way functions for arbitrary polynomial
copy counts. Our constructions protect
quantum ciphertexts under classical reusable keys and avoid both QROM and iO.

Recent breakthroughs established unconditional one-time private-key unclonable
encryption without random oracles: Ananth, Ragavan, and Sahai~\cite{ars26}
achieved unconditional one-bit unclonable encryption from Pauli eigenstates with
exponentially small advantage; Botteron, Designolle, and Fawzi~\cite{bdf26}
showed that for correct binary schemes whose associated operators form a POVM
for each key, the optimum average of the two guessing marginals is at least
$3/4$ (Proposition~4.2), not a lower bound on joint success; and Bhattacharyya,
Broadbent, and Culf~\cite{bbc26} proved unconditional unclonable
indistinguishability for Clifford encodings of arbitrary polynomial-length
messages with superlogarithmic qubit overhead. As attributed in
Section~\ref{sub:pk-bbc-reduction}, Part~II directly adapts the Clifford
message-pair reduction of~\cite{bbc26}, and builds on it with pre-separation
Clifford integrity and post-separation replay-oracle operator bounds for both
consumed-input and coherent XOR interfaces.

Two recent preprints illustrate different security boundaries:
\begin{itemize}
\item \emph{Wang and Tan}~\cite{wt27} (received January~1, 2027; approved
January~3, 2027) establish information-theoretic \emph{one-time private-key}
unclonable encryption using BB84 product-state encodings at every fixed rate
below $1/2$ bit per qubit, together with a matching $1/2$ capacity converse for
states conditional on the message, key and coins, with vanishing advantage
and mean error. Their game has no adaptive decryption oracle.
\item \emph{Peng and Wu}~\cite{pw-batch} study stateless public-key encryption
from decisional matrix LWE for polynomial batches of $q$ fresh ciphertexts and
$q+1$ receivers. The series began December~31, 2026. Version~1.1.2 covers
chosen-plaintext batches; version~1.2.0 (revised January~1, deposited January~2,
2027) allows adaptive coherent decryption until separation in the common-bit
game. Unlike Part~II, it gives no post-disclosure replay oracle.
\end{itemize}
Our January~2, 2027 preprints~\cite{pw-classical,pw-coherent} treat multi-user,
multi-challenge IND-CCA2 and coherent IND-qCCA2 from Plain LWE, respectively.
Other keys may be disclosed but challenged users' keys may not. Part~I draws
on Wiesner's conjugate coding~\cite{wiesner}, the BB84 encoding~\cite{bb84},
the corresponding monogamy game~\cite{tfkw}, the improved two-party
distributed point functions of Boyle, Gilboa, and Ishai~\cite{bgi}, and the simultaneous Goldreich--Levin
framework of Coladangelo, Liu, and Xie~\cite{clx}.

\subsection*{\pdfbookmark[2]{Finite verification}{finite}Finite verification}

The accompanying standalone Python script \texttt{verify.py} runs $15$
deterministic finite check groups (nine for Part~I and six for Part~II) using
only the Python standard library and exact integer, rational, and Gaussian
rational arithmetic (with one floating-point check of the BB84 block-permutation
sum). For Part~I it checks parameter arithmetic, the small rational Gaussian CDF
sampler, distributed point-function identities and uniform marginals, polynomial
field hashing and coherent oracle inversion, key reconstruction, equality-query
telescoping, parity filter PSD inequalities, shifted-row independence, and the
$K=1$ amplification constants. Part~II tests selected parameter instances,
normal-form signs and binary collisions, deterministic full-dimension header
equations at $n=\ell=1$, and exhaustive conditioning in a separate small model.
It checks examples of phase approximation, rounding, affine shifts, denominator
invariance, Pauli signs and intersections, scores and resolvents. Mixed products
($j=0,1,2$) and the double correction use one two-qubit operator family averaged
over all $360$ labeled bases; larger sizes test scalar bounds only. Other checks
cover coherent Fourier squares and opening counts. These tests support the algebraic and parameter
calculations; they do not replace the asymptotic proofs, quantify over all
adversaries, or assess concrete LWE hardness.

\section*{\pdfbookmark[1]{Author contributions and use of AI}{disclosure}Author contributions and use of AI}

Peiwei Wu and Qian Peng conceived the research program, shaped the theoretical
framework and proof strategy, reviewed and revised the manuscript, and take
responsibility for the content of the paper. AI tools (Antigravity and Codex)
assisted with proof exploration, verification scripting, and manuscript
preparation.

\renewcommand{\refname}{\pdfbookmark[1]{References}{references}References}

\end{document}